\documentclass[12pt,a4paper,twoside]{amsart}
\usepackage{enumitem}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools}
\usepackage{geometry,microtype}
\usepackage{fancyhdr}
\usepackage[hypertexnames=false,hidelinks]{hyperref}
\hypersetup{bookmarksdepth=2,pdfauthor={Kefeng Liu and Yang Shen},pdftitle={Algebraic approximation of minimal K\"ahler spaces}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\title[Algebraic approximation of minimal K\"ahler spaces]{Algebraic approximation of minimal K\"ahler spaces}

\author{Kefeng Liu}
\address{Mathematical Sciences Research Center, Chongqing University of Technology,
Chongqing 400054, China. \newline Department of Mathematics, University of
California at Los Angeles, Los Angeles, CA 90095-1555, USA}
\email{liu@math.ucla.edu}
\author{Yang Shen}
\address{Mathematical Sciences Research Center, Chongqing University of Technology,
Chongqing 400054, China}
\email{syliuguang2007@163.com}
\date{November 28, 2026. Revised December 22, 2026}
\begin{document}

\begin{abstract}
Let $X$ be a connected compact K\"ahler space with klt singularities and
semiample canonical divisor. We construct a locally trivial deformation
of $X$ over a disk in which the projective fibers are dense and the
Iitaka morphisms have a fixed target $Y$. If $\omega_X^{[m]}$ is pulled
back from an ample line bundle on $Y$, the relative reflexive canonical
power descends in the same degree $m$. Under K\"ahler abundance the
construction proves Peternell's conjecture.

For smooth $X$ we characterize the projective fibers on its full reduced
Kuranishi space by rational Hodge classes in a quotient of $H^2(X,\mathbf Q)$
determined by $c_1(K_X)$. Each fiber is projective precisely when the
image of its K\"ahler cone in this quotient contains a rational class.
The projective locus is dense in every irreducible component. At a
regular parameter where a rational class has a K\"ahler lift, its Hodge
locus is smooth of codimension $h^{0,2}(X)-h^{0,2}(Y')$, where $Y'$ is
a smooth projective model of the central Iitaka base. Vertical vector
fields and bivectors supply all directions needed for transversality.
On a prescribed deformation the full period equation also detects
isolated intersections of higher multiplicity.
\end{abstract}

\maketitle

\tableofcontents

\setlength{\parskip}{5pt}
\setlength{\baselineskip}{15pt}
\vspace{-20pt}

\section{Introduction}

Let $X$ be a connected compact K\"ahler space. Peternell conjectured
that $X$ admits an algebraic approximation if $X$ is a minimal model
\cite[Conjecture~1.2]{Graf}, \cite[Conjecture~1.5]{Lin}. For a
$\mathbf Q$-factorial terminal space, minimality means that $K_X$ is
nef. In Lin's definition the parameters with Moishezon fiber are
dense \cite[Definition~1.2]{Lin}. Here we seek a proper flat deformation
over a disk for which the parameters with projective fiber are dense.
For singular $X$ we require
the deformation to be locally analytically trivial along the central
fiber. When $K_X$ is semiample, we ask in addition that the Iitaka
morphism extend over the disk with its target fixed. For smooth $X$
with semiample $K_X$, we also determine the projective locus in the
full reduced Kuranishi space, where the Iitaka target may vary.

Lin proved algebraic approximation for compact K\"ahler threefolds
with rational singularities and for compact K\"ahler manifolds of
algebraic dimension $\dim X-1$
\cite[Corollaries~1.4 and~1.6]{Lin}, \cite[Theorem~1.1]{LinCodimOne}.
For fibrations with abelian general fiber over a smooth projective
curve he constructed approximations locally trivial over the curve
\cite[Corollary~1.3]{LinAbelian}. Bakker, Guenancia and Lehn proved
locally trivial approximation for compact klt K\"ahler spaces with
$c_1(K_X)=0$ in $H^2(X,\mathbf Q)$ \cite[Theorem~B]{BGL}.

We prove the following fixed-base approximation theorem for klt spaces.

\begin{theorem}\label{thm:main}
Let $f:\, X\to Y$ be the Iitaka morphism of a connected compact
K\"ahler space $X$ with klt singularities and semiample $K_X$. There
exist a locally trivial deformation $\pi:\mathcal X\to\Delta$ over a
disk and a morphism $F:\mathcal X\to Y\times\Delta$ over $\Delta$
extending $f$, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $t\in\Delta$, the fiber $X_t$ is klt and K\"ahler,
and $f_t:X_t\to Y$ is its Iitaka morphism with connected fibers.
\item The set $\{t\in\Delta:X_t\text{ is projective}\}$ is dense in $\Delta$.
\end{enumerate}
\end{theorem}

More precisely, fix $m>0$ such that the reflexive power
$\omega_X^{[m]}=(\omega_X^{\otimes m})^{**}$ is $f^*A$ for an ample
line bundle $A$ on $Y$. Proposition~\ref{prop:fixed-base-descent} gives,
after shrinking $\Delta$, a line bundle $\mathcal A$ on $Y\times\Delta$,
ample over $\Delta$, such that
\[
  \omega_{\mathcal X/\Delta}^{[m]}\simeq F^*\mathcal A,\qquad
  \mathcal A_0\simeq A,\qquad
  \mathcal A_t\otimes A^{-1}\in\operatorname{Pic}^0(Y).
\]
Corollary~\ref{cor:fixed-base-multiples} gives base change for the
sections in every positive multiple of degree $m$.

\begin{corollary}\label{cor:pet}
Under K\"ahler abundance, every connected compact K\"ahler space with
terminal singularities and nef canonical divisor admits a locally
trivial algebraic approximation.
\end{corollary}

\begin{proof}
Abundance gives a base-point-free Cartier multiple of $K_X$, and
terminal singularities are klt. Apply Theorem~\ref{thm:main}.
\end{proof}

Hacon and Wang prove strong locally trivial algebraic approximation for
compact K\"ahler varieties with canonical singularities and nef $K_X$.
Their fixed-target theorem extends a morphism with connected fibers onto
a normal projective variety when a reflexive power of $\omega_X$ is
pulled back from the target \cite[Theorems~1.2 and~1.4]{HWApprox}.
For the Iitaka morphism, the two proofs use the same birational
constructions. Both pass to a resolution of a local index-one cover to
identify $R^jf_*\mathcal O_X$ with the direct image of the sheaf of
vertical reflexive $j$-vectors. Both also resolve the main component
of the fiber product with a resolution of the Iitaka base. In each
proof, vertical vector fields and Hamiltonian gluing associated with
vertical bivectors give the fixed-base deformation directions.
Contraction with a K\"ahler class along these directions is surjective
modulo classes pulled back from the base \cite[\S\S2--4]{HWApprox}.

For the abundance implication in the canonical case see
\cite[Lemma~1.5]{HWApprox} and the good minimal model theorem
in \cite[Corollary~1.2]{HW}. Other formulations use logarithmic
Iitaka subadditivity for smooth projective pairs
\cite[Theorem~1.2]{OpenAIKahlerAbundance},
\cite[Theorem~1.2]{OpenAIAlgebraicAbundance},
\cite[Corollary~6.2]{OpenAIIitaka}, or good divisorial Zariski
decompositions \cite[Corollary~1.2]{HuLiuGood}.

\subsection*{The projective locus of a smooth minimal model}
Suppose that $X$ is smooth and $K_X$ is semiample. Let
$S=\operatorname{Def}(X)_{\mathrm{red}}$ be a small marked
representative of the reduced Kuranishi germ. Write $k=\kappa(X)$,
$\eta=c_1(K_X)$ and $H_{\mathbf Q}=H^2(X,\mathbf Q)$. Define
\begin{equation}\label{eq:canonical-period-quotient}
 Q_{\mathbf Q}=H_{\mathbf Q}/C_{\mathbf Q},\qquad
 C_{\mathbf Q}=
 \begin{cases}
 \ker\bigl(\eta^{k-1}\smile-:\,H_{\mathbf Q}\longrightarrow
                   H^{2k}(X,\mathbf Q)\bigr),& k\geq1,\\
 0,& k=0 .
 \end{cases}
\end{equation}
Cup product with a power of the flat $(1,1)$-class $\eta$ has fixed
Hodge bidegree on every fiber. The quotient
in \eqref{eq:canonical-period-quotient} therefore inherits a Hodge
filtration. Let $\mathcal K_t^Q$ be the image of the K\"ahler cone of
$X_t$ in $Q_{\mathbf R}$. For $q\in Q_{\mathbf R}$ denote by $Z(q)$
the zero set of the holomorphic section $s_q(t)=q_{\mathbf C}\bmod F^1Q_t$.

\begin{theorem}\label{thm:projective-locus}
After shrinking $S$, each $K_{X_t}$ is semiample. Let $Y'_t$ be a
smooth projective model of the Iitaka base of $X_t$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The set of projective parameters is
\begin{equation}\label{eq:projective-parameters}
 S_{\mathrm{proj}}=\bigcup_{q\in Q_{\mathbf Q}}
         \{\,t\in Z(q):q\in\mathcal K_t^Q\,\}.
\end{equation}
For each $q$, the indicated set is relatively open in $Z(q)$.
\item If $b\in S_{\mathrm{reg}}$ and $q\in Q_{\mathbf Q}$ has a
K\"ahler lift on $X_b$, the germ $(Z(q),b)$ is smooth of codimension
\begin{equation}\label{eq:projective-codimension}
           r=h^{0,2}(X_b)-h^{0,2}(Y'_b).
\end{equation}
The integer $r=\dim_{\mathbf C}Q_t^{0,2}$ is locally constant on $S$.
\item The projective locus is dense in every irreducible component
of $S$. If $r=0$, every fiber is projective. If $r>0$, the projective
locus has measure zero on $S_{\mathrm{reg}}$.
\end{enumerate}
\end{theorem}

In bidegree $(2,0)$ the kernel in \eqref{eq:canonical-period-quotient}
consists exactly of the holomorphic two-forms pulled back from
$Y'_t$, and in bidegree $(0,2)$ of their complex conjugates. The quotient is defined on the
whole deformation space without choosing a simultaneous resolution
of the Iitaka bases. In a $d$-dimensional regular open set, every
projective point lies on a $(d-r)$-dimensional analytic germ consisting
of projective fibers. Formula \eqref{eq:projective-parameters} and
countability show that this dimension is maximal. At singular parameters
one still has a description by entire components of integral Hodge
loci (Proposition~\ref{prop:polarized-components}).

For example, let $X=T\times C_1\times C_2$, where $T$ is a
nonprojective two-dimensional torus and both curves have genus six.
The Iitaka base is $C_1\times C_2$. By the K\"unneth formula,
$h^{0,2}(X)=1+24+36=61$ and $h^1(X,T_X)=28+15+15=58$.
Thus the absolute period differential at $X$ cannot surject onto
$H^{0,2}(X)$. The quotient removes the $36$ dimensions pulled back
from the base. Each Hodge locus in \eqref{eq:projective-parameters}
has codimension $25$ at points of $S_{\mathrm{reg}}$ where the class
has a K\"ahler lift.

For any flat real lift $a$ of $q$, the normalized period blocks give
coordinates for $a_{\mathbf C}\bmod F^1H^2(X_t,\mathbf C)$
\cite[Theorem~1.2, (23), and \S5, (71)]{HodgeII}. Projection to
$Q_{\mathbf C}/F^1Q_t$ gives $s_q(t)$, whose vanishing defines $Z(q)$.
On a prescribed smooth $r$-dimensional family the
linearized equation can lose rank. If the full equation for a real
class with a K\"ahler lift has an isolated zero of length $\mu$, each
sufficiently close rational class outside the local discriminant gives
exactly $\mu$ simple zeros on the prescribed family, all with projective fiber
(Proposition~\ref{prop:period-contact}).

\subsection*{The deformation directions}
To prove Theorem~\ref{thm:main}, we construct deformations over $Y$
whose period differential is surjective modulo classes from $Y$.
Let $\mathcal V^j$ be the sheaf on $Y$ of vertical reflexive
$j$-vectors on $X$. Contraction with the \v{C}ech class
of a K\"ahler form $\omega$ identifies $\mathcal V^j$ with
$R^jf_*\mathcal O_X$ across the critical values of $f$
(Proposition~\ref{prop:direct}). The resulting splitting in degree
two is
\begin{equation}\label{eq:intro-vertical-splitting}
 H^2(X,\mathcal O_X)/f^*H^2(Y,\mathcal O_Y)
       \simeq H^1(Y,\mathcal V^1)\oplus H^0(Y,\mathcal V^2).
\end{equation}
The first summand in \eqref{eq:intro-vertical-splitting} gives
cocycles of vertical vector fields. Contracting the bivectors in the second
summand with $i\partial(\rho_i-\rho_j)$ for local potentials $\rho_i$ gives the
Hamiltonian cocycles. Proposition~\ref{prop:diagram} integrates both
sets of directions over a polydisk $\Delta^N$ of dimension
$N=h^1(Y,\mathcal V^1)+h^0(Y,\mathcal V^2)$, together with a
resolution $p:\,W\to X$ and a map $h:\,W\to B$ to a smooth
projective model $B$ of $Y$. For a flat real class $\alpha$ on
the family $\mathcal W\to\Delta^N$, let $R_\alpha(t)$ be the image
of $\alpha_t^{0,2}$ in $H^{0,2}(W_t)/h_t^*H^{0,2}(B)$. If $\alpha$
has type $(1,1)$ at $0$ and $\kappa(v)$ is the Kodaira--Spencer class
of $\mathcal W$ in the direction $v\in T_0\Delta^N$, then
\begin{equation}\label{eq:relative-linear-term}
 d_0(-R_\alpha)(v)=\kappa(v)\mathbin{\lrcorner}\alpha
                         \bmod h^*H^{0,2}(B).
\end{equation}
For $\alpha=p^*[\omega]$, the two sets of directions span the
target in \eqref{eq:relative-linear-term}. On a component of a
general fiber of $h$, the form $p^*\omega$ satisfies the strict
Morse inequality \eqref{eq:rel-morse}. Theorem~\ref{thm:relative-density}
gives dense Moishezon parameters for $W_t$. Since $W_t\to X_t$ is a
modification and $X_t$ is K\"ahler with rational singularities, Namikawa's
criterion gives projectivity of the corresponding $X_t$
\cite[Theorem~1.6]{Nam}.
Proposition~\ref{prop:fixed-base-descent} identifies each $f_t$ with
the Iitaka morphism by descending the pluricanonical bundle in the
original degree $m$. For smooth $X$ the polydisk embeds in $S$
(Corollary~\ref{cor:kuranishi-polydisk}). In the proof of
Theorem~\ref{thm:projective-locus} we use the same construction at
each nearby regular parameter, with its own Iitaka morphism and
K\"ahler class. Surjectivity on the canonical quotient gives the codimension in
\eqref{eq:projective-codimension} on the full regular locus.

\subsection*{Rational curves and curvature}
The cone theorem gives a numerical obstruction to nefness that can
be read on every nonempty pluricanonical system.

\begin{corollary}[Rational curves]\label{cor:rational-curves}
Let $X$ be a connected compact K\"ahler space with terminal singularities.
Then $K_X$ is nef if $X$ contains no rational curve, or if the base
locus of some nonempty Cartier system $|mK_X|$, $m>0$, contains no
rational curve. For smooth $X$, nefness also follows if $c_1(T_X)$
vanishes on the image of $\pi_2(X)$ in $H_2(X,\mathbf Z)$.
Under K\"ahler abundance, each hypothesis gives a locally trivial
algebraic approximation.
\end{corollary}

Indeed, a $K_X$-negative rational curve lies in the base locus of
every nonempty Cartier pluricanonical system. For instance, a compact
K\"ahler manifold of dimension at least two with no positive-dimensional
proper analytic subvarieties contains no rational curve. Under abundance,
Corollary~\ref{cor:rational-curves} gives an approximation in this case.

\begin{corollary}[Curvature]\label{cor:curvature}
Let $X$ be a connected compact K\"ahler manifold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item\label{item:curvature-ricci}
Suppose that for some K\"ahler form $\omega_0$ and every $\varepsilon>0$
there exists a K\"ahler form $\omega_\varepsilon$ with
$[\omega_\varepsilon]=[\omega_0]$ such that
\begin{equation}\label{eq:ricci-bound}
            \operatorname{Ric}(\omega_\varepsilon)\leq\varepsilon\omega_0 .
\end{equation}
Then $K_X$ is nef. Under K\"ahler abundance, $X$ has a smooth
approximation over a disk with fixed Iitaka base and dense projective
parameters, and every K\"ahler class on each fiber contains a metric with
nonpositive Ricci form.
\item\label{item:curvature-anticanonical}
If $-K_X$ has a smooth Hermitian metric of semipositive curvature,
$X$ has a smooth deformation over a polydisk with dense projective
parameters. In particular, the conclusion holds if $c_1(X)=0$ in $H^2(X,\mathbf R)$.
\item\label{item:curvature-bisectional}
If $X$ has a K\"ahler metric of nonpositive holomorphic bisectional
curvature, $K_X$ is semiample and $X$ has a smooth approximation
over a disk with fixed Iitaka base and dense projective parameters.
\end{enumerate}
\end{corollary}

The Ricci bound \eqref{eq:ricci-bound} is equivalent to nefness of
$K_X$ by Yau's theorem. In the anticanonical case, parallel
two-forms give the required deformation directions. For nonpositive
holomorphic bisectional curvature the torus bundle structure of
G.~Liu \cite[Theorem~2]{LiuB} gives semiampleness. Cao obtained
projective fibers along a sequence tending to the center in these
last two cases, with a real analytic metric in the bisectional
curvature case \cite[Main Theorem]{CaoApprox}.

\section{Vertical tensors and higher direct images}\label{sec:direct}

Throughout this section $f:\, X\to Y$ is a surjective holomorphic map
with connected fibers from a connected compact K\"ahler space with klt
singularities onto a normal connected complex space. We assume that
$\omega_X^{[m]}\simeq f^*A$ for some $m>0$ and some line bundle $A$ on $Y$.

The deformation directions needed for Theorem~\ref{thm:main} come from two
summands of $H^2(X,\mathcal O_X)$. To represent them by vector fields and
bivectors on $X$, we identify the higher direct images $R^qf_*\mathcal O_X$
over the whole base, including the critical values of $f$.

\begin{definition}[Vertical reflexive tensors]
The sheaf $\mathcal V^q$ on $Y$ consists of those sections $P$ of
$f_*((\bigwedge^qT_X)^{**})$ that satisfy
\[
 P_x\in\bigwedge\nolimits^q\ker(df_x:\, T_xX\longrightarrow T_{f(x)}Y)
\]
at every point $x$ of the smooth submersion locus in the domain of $P$.
\end{definition}

Choose local potentials $\omega=i\partial\bar\partial\rho_i$ for a
K\"ahler form on $X$. Their differences are pluriharmonic, so
$\lambda_{ij}=i\partial(\rho_i-\rho_j)$ is locally the differential of
a holomorphic function. These one-forms represent the class
$[\lambda]\in H^1(X,\Omega_X^1)$ associated with $\omega$
\cite[\S6.1, (6.3)]{BGL}. We reserve $[\omega]$ for its real cohomology class.

\begin{definition}[Contraction with the K\"ahler class]
Using the \v{C}ech cup product on ordered intersections
\cite[Tag 07MB]{StacksCup}, we define
\begin{equation}\label{eq:vertical-contraction}
 c_\omega^q:\,\mathcal V^q\longrightarrow R^qf_*\mathcal O_X,\qquad
 P\longmapsto\big[P(\lambda_{i_0i_1},\ldots,\lambda_{i_{q-1}i_q})\big].
\end{equation}
The evaluations on $X_{\rm reg}$ extend across $X_{\rm sing}$ by normality.
\end{definition}

On a resolution the pullback of $\omega$ may degenerate along the
exceptional locus. We first prove a relative Lefschetz isomorphism
using only the positivity that remains on the general fiber.

\begin{lemma}[Relative Lefschetz isomorphism]\label{lem:relative-lefschetz}
Let $g:\, M\to U$ be a proper holomorphic map from a smooth K\"ahler
$n$-fold to a normal connected Stein space.
Suppose that $g$ maps every component of $M$ onto $U$ and that $\beta$ is a
smooth closed semipositive real $(1,1)$-form on $M$ whose restriction to each
component of a general smooth fiber is positive definite on a dense
open subset. For $1\le q\le n$, we denote by
$\mathcal F\subset g_*\Omega_M^{n-q}$ the subsheaf of forms $\gamma$
satisfying $g^*\xi\wedge\gamma=0$ for every local holomorphic one-form
$\xi$ on $U$. Then
\[
 \mathcal F\longrightarrow R^qg_*\omega_M,\qquad
 \gamma\longmapsto[\beta^q\wedge\gamma]
\]
is an isomorphism.
\end{lemma}

\begin{proof}
After restricting to a Stein neighborhood in $U$, we choose a proper
embedding of this neighborhood into $\mathbf C^N$. Write
$\widetilde y_j=y_j\circ g$ for the pullbacks of the ambient
coordinates. The equations $d\widetilde y_j\wedge\gamma=0$ define
$\mathcal F$ as a coherent kernel. For a K\"ahler form $\theta$ on $M$
and $s\ge0$, consider
\begin{equation}\label{eq:exceptional-kahler}
 L_s:\,\mathcal F\longrightarrow R^qg_*\omega_M,\qquad
 \gamma\longmapsto[(\beta+s\theta)^q\wedge\gamma].
\end{equation}

\smallskip\noindent\emph{Surjectivity for $s>0$.}
Takegoshi's splitting with trivial coefficients sends a class
in $H^q(M,\omega_M)$ to a constant multiple of $*_{\beta+s\theta}u$, where
$u$ is its harmonic representative for the exhaustion
$\sum_j|\widetilde y_j|^2$ and $*_{\beta+s\theta}$ is the complex-linear
Hodge star for this metric \cite[Theorem~5.2(i), (iv)]{Takegoshi}. The pointwise identity
\[
 \sum_{j=1}^N
 \bigl|(d\overline{\widetilde y_j}\wedge)^*u\bigr|_{\beta+s\theta}^2=0
\]
in the proof of part~(ii) \cite[p.~405]{Takegoshi} forces each summand to
vanish. The Hodge star identity gives $d\widetilde y_j\wedge *_{\beta+s\theta}u=0$
for every $j$. Thus Takegoshi's right inverse takes values in
$\mathcal F(U)$. Since $U$ is Stein, $H^q(M,\omega_M)$ is the space of
sections of $R^qg_*\omega_M$ over $U$. Applying the same argument on
Stein neighborhoods gives surjectivity on stalks.

\smallskip\noindent\emph{Injectivity for $s\ge0$.}
In submersion coordinates, every nonzero term of $\gamma$ must contain
all the base differentials. If $q>n-\dim U$, the degree $n-q$ is less
than $\dim U$, so $\gamma$ vanishes on the submersion locus. Thus $\mathcal F=0$ by density, and
surjectivity of $L_1$ gives $R^qg_*\omega_M=0$ in these degrees.

Suppose $q\le n-\dim U$ and $L_s(\gamma)=0$. Near a general smooth fiber $M_y$,
choose a local volume form $\nu$ on the base. We can write
$\gamma=g^*\nu\wedge\gamma'$ in submersion coordinates. The restriction
of $\gamma'$ to $M_y$ is independent of this local factorization, since
two choices differ by terms containing a base differential. It defines
a holomorphic $(\dim M_y-q)$-form $\gamma_y$ on $M_y$. Under the canonical
identification $\omega_M|_{M_y}\simeq\omega_{M_y}\otimes(\omega_U|_y)$,
the restriction of $L_s(\gamma)$ to $H^q(M_y,\omega_M|_{M_y})$
gives, up to sign, $\bigl[(\beta+s\theta)^q|_{M_y}\wedge\gamma_y\bigr]\otimes\nu_y$.
Since $L_s(\gamma)=0$, pairing the restricted class with $\overline{\gamma_y}$ on each
component $C$ of $M_y$ gives, as in
\cite[\S4, Claims~4.4--4.5]{GrafSchwald},
\[
 i^{(\dim C-q)^2}\int_C\gamma_y\wedge\overline{\gamma_y}
                        \wedge\bigl((\beta+s\theta)|_C\bigr)^q=0 .
\]
The integrand is nonnegative. Wherever $\beta|_C$ is positive definite, the integrand vanishes
only if $\gamma_y=0$. This open set is dense in $C$, so $\gamma_y$
vanishes on every component of $M_y$. The local expression for
$\gamma$ then gives $\gamma=0$ over the general smooth fibers and,
by density, on $M$.

\smallskip\noindent\emph{Surjectivity at $s=0$.}
Using the isomorphism $L_1$ to identify the target with $\mathcal F$, we obtain the
endomorphism $L_1^{-1}L_s$, which depends polynomially on $s$ by
\eqref{eq:exceptional-kahler}. The sheaf $\mathcal F$ is torsion-free,
since every component of $M$ dominates $U$. If its rank is zero, then $\mathcal F=0$ and $L_0$ is an isomorphism.
Suppose that $\mathcal F$ has positive rank, and let $U^\circ$ be its
locally free locus in $U_{\rm reg}$. This locus is connected and its complement in
$U$ has codimension at least two. On $U^\circ$ the nowhere vanishing
functions $\det(L_1^{-1}L_s)$ converge locally uniformly to $\det(L_1^{-1}L_0)$ as
$s\downarrow0$. Injectivity at $s=0$ makes the limiting determinant generically nonzero.
By Hurwitz's theorem it is nowhere zero on
$U^\circ$.

To extend the inverse, write $\det(tI-L_1^{-1}L_0)=tQ(t)+a_0$ on $U^\circ$.
Normality extends the coefficients of $Q$ and the function $1/a_0$
holomorphically to $U$. They define an endomorphism
$-a_0^{-1}Q(L_1^{-1}L_0)$ of $\mathcal F$ on all of $U$. Cayley--Hamilton shows that this endomorphism is a two-sided inverse to
$L_1^{-1}L_0$ on $U^\circ$. Both identities extend to $U$ since $\mathcal F$
is torsion-free, so $L_1^{-1}L_0$ and hence $L_0$ are isomorphisms.
\end{proof}

\begin{proposition}\label{prop:direct}
The contraction \eqref{eq:vertical-contraction} is an isomorphism for
every $q\geq1$. Both sides vanish for $q>\dim X-\dim Y$.
\end{proposition}
\begin{proof}
On a local cyclic cover a volume form identifies multivectors with
differential forms. Under this identification \eqref{eq:vertical-contraction}
becomes the relative Lefschetz map, up to sign. Taking invariants gives the
isomorphism on $X$.

\noindent\textit{Step 1 (the cyclic cover).}
Over a connected Stein open set $U\subset Y$ trivializing $A$, the
induced trivialization of $mK_X$ defines a quasi-\'etale cyclic cover
$\tau:\, Z\to f^{-1}(U)$ with a generator $\sigma$ of $\omega_Z$.
For a prime divisor $F$ over $Z$ of ramification index $e$ over a divisor
$D$ above $f^{-1}(U)$, the ramification formula reads
$a(F,Z)+1=e(a(D,f^{-1}(U))+1)>0$. Thus $Z$ is klt, and it is canonical
since $K_Z$ is Cartier.

We choose a projective resolution $\pi:\, M\to Z$. The composite
$p=\tau\circ\pi$ is projective. Let $\kappa$ be the curvature of a relatively ample line bundle, chosen
positive on $\ker dp$. For each $U'\Subset U$, properness ensures that
$p^*\omega+\varepsilon\kappa$ is K\"ahler over $U'$ for all sufficiently
small $\varepsilon>0$. Each component of $M$ dominates $U$. The locus where $p$ is
\'etale over $f^{-1}(U)\cap X_{\rm reg}$ is dense in each such component. Its
complement consequently meets each component of a general fiber of $f\circ p$
in a proper analytic subset. On the \'etale locus $p^*\omega$ is positive
definite.

By extension of forms across rational singularities and Takegoshi's
vanishing theorem \cite[Corollary~1.8 and Remark~1.9]{KebekusSchnell},
\cite[Theorem~6.5(ii)]{Takegoshi}, we have
\begin{equation}\label{eq:resolution-direct-images}
\begin{gathered}
 \pi_*\Omega_M^{\dim Z-q}=(\Omega_Z^{\dim Z-q})^{**}
       \quad(1\le q\le\dim Z),\\
 \pi_*\omega_M=\omega_Z,\qquad R^i\pi_*\omega_M=0\quad(i>0).
\end{gathered}
\end{equation}

\noindent\textit{Step 2 (comparison with the Lefschetz map).}
We use \eqref{eq:resolution-direct-images} to compare the source and target of the
contraction on $Z$ with those of the Lefschetz map on $M$. A $q$-vector
$P$ on $Z_{\rm reg}$ is vertical on the submersion locus precisely when
$(f\circ\tau)^*\xi\wedge\iota_P\sigma=0$ there for every base differential $\xi$.
For $1\le q\le\dim Z$, extension of forms to $M$ therefore identifies
the sheaf of vertical reflexive $q$-vectors for $f\circ\tau$ with the
sheaf $\mathcal F$ in the relative Lefschetz isomorphism for $f\circ p$. For the target, multiplication by $\sigma$ identifies
$\mathcal O_Z$ with $\omega_Z$, and the vanishing of the higher
$\pi$-direct images identifies $R^q(f\circ\tau)_*\omega_Z$ with $R^q(f\circ p)_*\omega_M$.
To compare the maps themselves, take a vertical $q$-vector $P$ and
let $\gamma$ denote the extension of $\iota_P\sigma$ to $M$. On
$Z_{\rm reg}$ we have
\[
 (\alpha_1\wedge\cdots\wedge\alpha_q)\wedge\iota_P\sigma
       =P(\alpha_1,\ldots,\alpha_q)\,\sigma ,
\]
where $\iota_{v_1\wedge\cdots\wedge v_q}=\iota_{v_q}\cdots\iota_{v_1}$.
Taking consecutive entries of $\tau^*\lambda$ for the $\alpha_j$ and
pulling back to $M$ identifies the contraction cocycle with
$(p^*\lambda)^{\cup q}\wedge\gamma$. Set $u_i=i\partial(p^*\rho_i)$ and
$\beta=p^*\omega$. Then $\delta u=-p^*\lambda$ and
$\bar\partial u_i=-\beta$. For $1\le r\le q$, apply the total differential
$\delta+(-1)^a\bar\partial$ in \v{C}ech degree $a$ to
$\beta^{q-r}\wedge(u\cup(p^*\lambda)^{\cup(r-1)})\wedge\gamma$.
The resulting coboundary is
\[
 -\beta^{q-r}\wedge(p^*\lambda)^{\cup r}\wedge\gamma
 +(-1)^r\beta^{q-r+1}\wedge(p^*\lambda)^{\cup(r-1)}\wedge\gamma .
\]
Successively replacing the $q$ factors of $p^*\lambda$ therefore gives
the map $\gamma\mapsto(-1)^{q(q+1)/2}[\beta^q\wedge\gamma]$.
Lemma~\ref{lem:relative-lefschetz} applies to $\beta$ by Step~1.

\noindent\textit{Step 3 (invariants under the covering group).}
The covering group $G$ preserves $\tau^*\lambda$. Contraction with this
cocycle is therefore $G$-equivariant for
any choice of the volume form $\sigma$. \'Etale descent and reflexive extension on $Z$ and $f^{-1}(U)$
identify the invariant vertical reflexive $q$-vectors with $\mathcal V^q|_U$. Finiteness of $\tau$ and
averaging give $(R^q(f\circ\tau)_*\mathcal O_Z)^G=(R^qf_*\mathcal O_X)|_U$,
and the induced map is $c_\omega^q$. For all $q>\dim X-\dim Y$, vertical
$q$-vectors vanish by rank and $R^q(f\circ p)_*\omega_M=0$ by
\cite[Theorem~5.2(iii)]{Takegoshi}.
\end{proof}
\begin{remark}
For a projective hyperk\"ahler Lagrangian fibration with smooth base,
Matsushita's isomorphisms $R^qf_*\mathcal O_X\simeq\Omega_Y^q$
\cite{Matsushita} are induced by exterior powers of K\"ahler contraction
\cite[Proposition~2.4]{AbashevaRogov}. Reflexive versions over singular
bases appear in \cite[Proposition~3.6]{OuLagrangian},
\cite[Theorem~2.1.13]{Abasheva}.
\end{remark}

In degree zero, connectedness of the fibers and normality of $Y$ give
$f_*\mathcal O_X=\mathcal O_Y$. In positive degrees the contraction
cocycles in \eqref{eq:vertical-contraction} realize all the higher
direct images in a single complex.

\begin{proposition}\label{prop:leray}
In every degree $k$, the class $[\lambda]\in H^1(X,\Omega_X^1)$
associated with $\omega$ determines an additive splitting
\[
 H^k(X,\mathcal O_X)\simeq
 H^k(Y,\mathcal O_Y)\oplus
 \bigoplus_{\substack{p+q=k\\1\le q\le\dim X-\dim Y}} H^p(Y,\mathcal V^q).
\]
In degree two, the image of $H^1(X,T_X)$ under contraction with
$[\lambda]$ projects onto the last two summands of
\begin{equation}\label{eq:leray-two}
 H^2(X,\mathcal O_X)\simeq f^*H^2(Y,\mathcal O_Y)
 \oplus H^1(Y,\mathcal V^1)\oplus H^0(Y,\mathcal V^2).
\end{equation}
\end{proposition}
\begin{proof}
Choose a finite Stein cover $(U_i)$ of $X$ refining the potential
charts and the pullback of a Stein cover $(V_a)$ of $Y$. Write
$j_I:U_I\hookrightarrow X$ for a finite intersection. For Stein open
sets $W\subset X$ and $V\subset Y$, the intersections $U_I\cap W$ and
$U_I\cap f^{-1}V$ are Stein by the closed diagonal and graph embeddings.
Cartan's theorem~B gives $R^a j_{I*}\mathcal O_{U_I}=0$ and
$R^a(fj_I)_*\mathcal O_{U_I}=0$ for $a>0$. Hence every term of the
\v{C}ech resolution is $f_*$-acyclic, and the direct image complex
represents $Rf_*\mathcal O_X$. Pullback
of functions in degree zero and evaluation on the cup powers of
$\lambda$ in positive degrees define a map of complexes, with zero
differential on the source,
\begin{equation}\label{eq:leray-cochain-map}
 \mathcal O_Y\oplus\bigoplus_{q=1}^{\dim X-\dim Y}\mathcal V^q[-q]
 \longrightarrow f_*\check{\mathcal C}^{\,\bullet}((U_i),\mathcal O_X).
\end{equation}
On cohomology sheaves \eqref{eq:leray-cochain-map} is the identity in
degree zero and $c_\omega^q$ in positive degree. It is therefore a
quasi-isomorphism by Proposition~\ref{prop:direct}. To see that the induced
splitting depends only on $[\lambda]$, compare two representatives on a
common refinement. If $\lambda'-\lambda=\delta b$, the difference of
their $q$th cup powers is the coboundary of
\[
 \sum_{j=0}^{q-1}(-1)^j(\lambda')^{\cup j}\cup b\cup
                                    \lambda^{\cup(q-1-j)} .
\]
Evaluation on a local section of $\mathcal V^q$ commutes with restriction
and gives a cochain homotopy between the two maps. Taking hypercohomology gives the asserted direct sum. The map on
the first summand is $f^*:H^k(Y,\mathcal O_Y)\to H^k(X,\mathcal O_X)$.

We represent $v\in H^1(Y,\mathcal V^1)$ by vertical fields $v_{ab}$
on $f^{-1}(V_a\cap V_b)$ and denote their restrictions to the
refinement by $v_{ij}$. For $P\in H^0(Y,\mathcal V^2)$ we use the convention
$\gamma(P^\sharp\lambda)=P(\lambda,\gamma)$. The $T_X$-valued cocycles
$v_{ij}$ and $P^\sharp\lambda_{ij}$ contract with $[\lambda]$ to the
respective two-cocycles
\begin{equation}\label{eq:vertical-period-cocycles}
 \lambda_{jk}(v_{ij}),\qquad P(\lambda_{ij},\lambda_{jk}).
\end{equation}
Indeed, \eqref{eq:leray-cochain-map} sends the base one-cocycle
$v_{ab}$ to a cochain of bidegree $(1,1)$. On the common refinement, the indices $i,j$ select the restriction
$v_{ij}$ of the base cocycle, and evaluation by $\lambda_{jk}$ gives
the first cocycle in \eqref{eq:vertical-period-cocycles}. The global section
$P$ contributes in bidegree $(0,2)$, where evaluation on the cup square of
$\lambda$ gives the second cocycle. Under the splitting, these two-cocycles represent
$v\in H^1(Y,\mathcal V^1)$ and $P\in H^0(Y,\mathcal V^2)$,
respectively. Varying $v$ and $P$ independently gives the surjection
onto the two relative summands in \eqref{eq:leray-two}.
\end{proof}
\begin{remark}
The representatives in \eqref{eq:vertical-period-cocycles} specify the
two families of deformation directions in Section~\ref{sec:formal}.
Decomposition
theorems for canonical direct images are due to Koll\'ar and Fujisawa
\cite[Theorem~3.1]{KollarDecomposition}, \cite[Theorem~1]{Fujisawa}.
Graf and Schwald proved surjectivity of the contraction
when $Y$ is a point \cite[Theorem~4.1]{GrafSchwald}. For nonalgebraic
compact K\"ahler surfaces over a curve, Buchdahl used the directions in
$H^1(Y,f_*T_{X/Y})$ \cite[Lemma~2 and Proposition~3]{Buchdahl}.
\end{remark}

To compute the brackets, consider a general fiber $F$ over
$Y_{\rm reg}$. Generic flatness makes $F$ a local complete intersection
in the Cohen--Macaulay space $X$, hence Cohen--Macaulay. It is smooth
outside $F\cap X_{\rm sing}$ by generic smoothness. This intersection
has codimension at least two in $F$, so $F$ is normal by Serre's criterion.
After a choice of volume form on the smooth base near $f(F)$,
adjunction gives $\omega_F^{[m]}\simeq(\omega_X^{[m]})|_F\simeq
\mathcal O_F$. The isomorphism over $F\setminus X_{\rm sing}$ extends
by reflexivity.
Fix a log resolution of $X$. By generic smoothness for the maps to $Y$
from the resolution and its exceptional strata, the resolution restricts
to a log resolution of a general fiber $F$. Adjunction then gives the
discrepancy formula on $F$ by restriction from $X$. In particular $F$ is klt.

We choose cocycles $(v^\mu_{ab})$ for a basis of $H^1(Y,\mathcal V^1)$
on the cover $(V_a)$ of the base and bivectors $P_\nu$ forming a basis of
$H^0(Y,\mathcal V^2)$. Since $v^\mu_{ab}$ is defined on the entire
inverse image of $V_a\cap V_b$, its restriction to a general fiber over
$V_a\cap V_b$ is defined on $F\setminus X_{\rm sing}$ and extends to a
global reflexive vector field on $F$. The bivectors extend over $F$
in the same way. We may thus apply the Bochner principle to global
tensors on the compact klt space $F$ with torsion canonical class
\cite[Theorem~A]{CGGN}. They are parallel on $F_{\rm reg}$, so their
Schouten brackets vanish there. In submersion coordinates a bracket of
vertical tensors differentiates their coefficients only in fiber
directions. Its restriction is therefore the bracket just computed
on the fiber. The brackets vanish over general fibers and hence, by
holomorphicity, throughout their common domains. Thus
\begin{equation}\label{eq:vertical-schouten}
 [v^\mu_{ab},v^{\mu'}_{cd}]=0,\qquad
 [v^\mu_{ab},P_\nu]=0,\qquad [P_\nu,P_{\nu'}]=0 .
\end{equation}
In particular, $P(z)=\sum_\nu z_\nu P_\nu$ defines a Poisson bracket on
$\mathcal O_X$.

The bivector itself can acquire a pole on a resolution, even for a terminal
quotient. For $P=\partial_{z_1}\wedge\partial_{z_2}
+\partial_{z_3}\wedge\partial_{z_4}$ on $\mathbf C^4/\{\pm1\}$, the resolution
obtained by quotienting the blowup of the origin has a chart
$u=z_1^2$, $w_j=z_j/z_1$ in which $\{w_3,w_4\}_P=1/u$.
Section~\ref{sec:analytic} lifts the Hamiltonian vector fields by their flows.

\section{Hamiltonian gluing}\label{sec:formal}

Throughout this section and Section~\ref{sec:analytic}, $f:\, X\to Y$ is the
Iitaka morphism of Theorem~\ref{thm:main}, with $Y$ normal projective.
We integrate the two families of first-order directions in
Proposition~\ref{prop:leray} simultaneously over $Y$. Let $s_\mu$ and
$z_\nu$ be the coordinates corresponding to the chosen bases of
$H^1(Y,\mathcal V^1)$ and $H^0(Y,\mathcal V^2)$, respectively. Write
\[
 v_{ij}(s)=\sum_\mu s_\mu v^\mu_{ij},\qquad
 P(z)=\sum_\nu z_\nu P_\nu,\qquad
 \{a,b\}_z=P(z)(da,db)=(P(z)^\sharp da)(b).
\]
The open stars of a sufficiently fine triangulation form a good cover
refining the potential charts and the inverse images of the base cover.
On any nonempty double intersection the local primitives of
$\lambda_{ij}=i\partial(\rho_i-\rho_j)$
differ by constants. Since the intersection is contractible, they give a
holomorphic primitive $h_{ij}$. We take $h_{ji}=-h_{ij}$. The cocycle identity for $\lambda$ gives $d(\delta h)=0$, so
$\delta h$ is locally constant. The good cover computes
$H^2(X,\mathbf C)$. Restrict all cochains to a finite Stein
refinement $(U_i)$. Its finite intersections are Stein, so it
computes $H^2(X,\mathcal O_X)$. Since $X$ is compact
K\"ahler with rational singularities, the inclusion
of constant functions induces a surjection \cite[Proposition~6.3]{BGL}
\begin{equation}\label{eq:formal-constant-surjection}
 H^2(X,\mathbf C)\twoheadrightarrow H^2(X,\mathcal O_X).
\end{equation}
Consequently, on the same Stein cover every holomorphic two-cocycle
has the form $c+\delta b$, where $c$ is the restriction of a locally
constant cocycle on the good cover and $b$ is a holomorphic one-cochain.

\begin{proposition}\label{prop:formal}
Over $\operatorname{Spf}\mathbf C[[s,z]]$, with maximal ideal
$\mathfrak m=(s,z)$, there is a locally trivial formal deformation of $X$
with a map to the constant family with fiber $Y$. This map restricts
to $f$ on the special fiber.
The linear part of the transition on functions from $U_j$ to $U_i$ is
\begin{equation}\label{eq:tangents}
 \xi_{ij}=v_{ij}(s)+P(z)^\sharp dh_{ij}
 \ \in H^0(U_i\cap U_j,T_X)\otimes_{\mathbf C}
                  (\mathfrak m/\mathfrak m^2).
\end{equation}
\end{proposition}

\begin{proof}
We first exponentiate the vertical fields. To incorporate the bivectors,
we correct the Hamiltonians $h_{ij}$ order by order until the defect on
each triple intersection acts trivially.

\smallskip\noindent\emph{The transition group.}
By \eqref{eq:vertical-schouten}, the vertical fields in the cocycle
$v_{ij}(s)$ commute and preserve the bivector $P(z)$. Their exponentials
$\tau_{ij}=\exp(v_{ij}(s))$ are Poisson automorphisms satisfying
$\tau_{ij}\tau_{jk}=\tau_{ik}$. On $\mathcal O_X[[s,z]]$ each Poisson
bracket contributes a factor of $\mathfrak m$, so the
Baker--Campbell--Hausdorff product $*$ converges $\mathfrak m$-adically.
By the Jacobi identity,
$[P(z)^\sharp da,P(z)^\sharp db]=P(z)^\sharp d\{a,b\}_z$.
For a formal Hamiltonian $a$ and a translation $\tau$, the pair
$(a,\tau)$ therefore acts by $\exp(P(z)^\sharp da)\tau$. Composition
corresponds to the product
\[
 (a,\tau)(b,\tau')=(a*(\tau b),\tau\tau').
\]
A locally constant $a$ has $da=0$ and is fixed by translations, so
$(a,1)$ is central and acts trivially.

\smallskip\noindent\emph{The correction on triple intersections.}
For $i<j$ we construct $g_{ij}=(H_{ij},\tau_{ij})$ one degree at a
time in the parameters, starting with $H_{ij}\equiv h_{ij}\pmod{\mathfrak m}$.
For the reverse transition we set $g_{ji}=g_{ij}^{-1}$. The defect $d_{ijk}=g_{ij}g_{jk}g_{ik}^{-1}$
has trivial translation part and reduces to $(\delta h)_{ijk}$ modulo
$\mathfrak m$. On each quadruple intersection associativity implies
\begin{equation}\label{eq:hamiltonian-defect}
 d_{ijk}d_{ikl}=(g_{ij}d_{jkl}g_{ij}^{-1})d_{ijl}.
\end{equation}
Suppose the coefficients of $d$ in degrees below $\ell$ are locally
constant, as they are in degree zero. These coefficients are central
and hence contribute no bracket terms. Moreover $\tau_{ij}-1$ and
$\{H_{ij},\,\cdot\,\}_z$ both raise parameter degree. Conjugation by
$g_{ij}$ therefore acts as the identity on the degree-$\ell$ term modulo
$\mathfrak m^{\ell+1}$. In this quotient
\eqref{eq:hamiltonian-defect} reads
$d_{ijk}^{(\ell)}+d_{ikl}^{(\ell)}
=d_{jkl}^{(\ell)}+d_{ijl}^{(\ell)}$. Thus the degree-$\ell$ defect is
an ordinary holomorphic \v{C}ech two-cocycle with coefficients in
$\mathfrak m^\ell/\mathfrak m^{\ell+1}$. By
\eqref{eq:formal-constant-surjection} we can write $d^{(\ell)}=c+\delta b$, where $c$ is locally constant. Subtracting $b_{ij}$
from the degree-$\ell$ coefficient of $H_{ij}$ changes the defect in
that degree by $-(\delta b)_{ijk}$ and leaves every lower coefficient
fixed. The corrected defect now has locally constant coefficients
through degree $\ell$.

\smallskip\noindent\emph{The formal deformation.}
The corrected defects act trivially on functions modulo every
$\mathfrak m^{\ell+1}$. The transition automorphisms thus glue the
products $U_i\times\operatorname{Spec}(\mathbf C[[s,z]]/\mathfrak m^{\ell+1})$
compatibly in $\ell$. Each action fixes pullbacks from $Y$ by verticality,
so the local maps to the constant family with fiber $Y$ glue as well.
Finally $H_{ij}-h_{ij}$ has coefficients in $\mathfrak m$, and $P(z)$
itself has parameter degree one. The correction to the Hamiltonian
vector field therefore starts in $\mathfrak m^2$, giving exactly the
linear part \eqref{eq:tangents}.
\end{proof}

\begin{remark}
For smooth torus fibrations, translations occur in
Claudon's tautological families
\cite[Propositions~2.4 and~2.10]{ClaudonT}, with an equivariant version
in \cite[\S2.6.2]{Lin}. On compact holomorphic Poisson manifolds Hitchin
integrates the contraction of a closed $(1,1)$-form under the
$\partial\bar\partial$-lemma \cite[\S2]{HitchinPoisson}. Surjectivity of
the degree-two map \eqref{eq:formal-constant-surjection} lets Fiorenza
and Manetti integrate the contraction direction
\cite[Theorem~5.3]{FiorenzaManetti}, and lets Gualtieri deform the
holomorphic Poisson structure itself
\cite[Theorem~5.4]{GualtieriPoisson}. Here the same surjection supplies
the locally constant representative of the defect at each order of the
simultaneous gluing.
\end{remark}

\section{Analytic realization of the deformation diagram}\label{sec:analytic}

Choose a projective resolution $r:\,B\to Y$. In $X\times_Y B$ take the
reduced closure of the graph of $r^{-1}f$, normalize it, and take a
functorial projective resolution of the normalization. Denote the resulting
diagram by
\begin{equation}\label{eq:resolution-diagram}
 X\xleftarrow{\ p\ }W\xrightarrow{\ h\ }B,\qquad fp=rh .
\end{equation}
The map $p$ is a projective modification, so $W$ is compact K\"ahler.
A vertical field on $U\subset X$ lifts uniquely to a field on $p^{-1}U$
vertical over $B$. Its local flow acts on $U\times_Y B$ by the identity
on the second factor, preserving the graph and its reduced closure.
Normalization commutes with products with the smooth flow parameter,
and functorial resolution lifts the resulting local action on the normalization
\cite[Theorem~4.4 and Proposition~4.6]{GKKFlows},
\cite[Proposition~2.26 and Corollary~2.27]{BGL}. Any two lifts agree on the dense open set where $p$ is an isomorphism
and hence agree everywhere on $p^{-1}U$. We write
$\widetilde\xi_{ij}(v)$ for the lift of \eqref{eq:tangents} evaluated
at $v\in(\mathfrak m/\mathfrak m^2)^\vee$.

\begin{proposition}\label{prop:diagram}
Over a polydisk $(\Delta^N,0)$ with coordinates $t=(s,z)$ there exist a
locally trivial proper deformation $\mathcal X\to \Delta^N$ of $X$, a smooth
proper deformation $\mathcal W\to \Delta^N$ of $W$, and maps over $\Delta^N$
\[
 p_{\Delta^N}:\,\mathcal W\to\mathcal X,\qquad
 h_{\Delta^N}:\,\mathcal W\to B\times \Delta^N,\qquad
 f_{\Delta^N}:\,\mathcal X\to Y\times \Delta^N
\]
extending $p,h,f$ and satisfying $f_{\Delta^N}p_{\Delta^N}=(r\times\mathrm{id}_{\Delta^N})h_{\Delta^N}$.
For $v\in T_0\Delta^N=(\mathfrak m/\mathfrak m^2)^\vee$,
\begin{equation}\label{eq:diagram-ks}
 \kappa_{\mathcal X/\Delta^N,0}(v)=[\{\xi_{ij}(v)\}],\qquad
 \kappa_{\mathcal W/\Delta^N,0}(v)=[\{\widetilde\xi_{ij}(v)\}].
\end{equation}
After shrinking $\Delta^N$, the map $p_{\Delta^N}$ and all fiber maps $p_t$ are
modifications. Each $h_t$ is surjective, and each $f_t$ is surjective
with connected fibers and $f_{t*}\mathcal O_{X_t}=\mathcal O_Y$.
\end{proposition}

\begin{proof}
The transition maps lift order by order to the resolution. To realize
the diagram analytically, we retain its two Kodaira--Spencer maps and
approximate a formal point of a relative Hom space to first order.

\noindent\textit{Step 1 (lifting the transitions).}
In the transitions of
Proposition~\ref{prop:formal}, both $P(z)^\sharp dH_{ij}$ and
$v_{ij}(s)$ are vertical, so every coefficient of these vector fields
has a unique lift to $W$. The lifted exponentials satisfy the cocycle
identity wherever $p$ is an isomorphism. Applied to a local function, the two sides agree on this dense open set.
Their coefficients at each finite order are holomorphic, so they agree
on the whole overlap. The lifted transitions preserve $h$ and are
compatible with the transitions on $X$ via $p$.
Together with the formal family on $X$ they give deformations of
\eqref{eq:resolution-diagram} over every $\mathbf C[[s,z]]/\mathfrak m^{\ell+1}$.
The transition convention of Proposition~\ref{prop:formal} gives the two
first-order classes in \eqref{eq:diagram-ks}.

\noindent\textit{Step 2 (the universal diagram).}
To parametrize the three maps we work over the product
$\operatorname{Def}(W)\times\operatorname{Def}^{\mathrm{lt}}(X)$ of
the miniversal bases of Grauert--Douady and Flenner--Kosarew
\cite[Theorems~2.22 and~2.23]{BGL}. Over this product consider the relative Hom spaces at $p,h,f$,
keeping $B$ and $Y$ fixed. For a proper flat source the graphs form
an open subset of Pourcin's relative Douady space
\cite[Th\'eor\`eme~2]{Pourcin}. Indeed, the projection $q$ from the
universal subspace to the source is proper and is an isomorphism on
a graph fiber. After shrinking the parameter space, $q$ is finite
by upper semicontinuity of fiber dimension and properness of the
source over the parameters. Both $\mathcal O$ of the source and
$q_*\mathcal O$ of the universal subspace are flat over the parameter
space, the latter by finiteness of $q$ and flatness of the universal
subspace. The unit $\mathcal O\to q_*\mathcal O$ is an isomorphism
on the graph fiber. Nakayama's lemma first kills its cokernel and
then, using flatness over the parameters, its kernel. This argument
also applies to nonreduced parameter spaces.

On the product of the three relative Hom spaces, the two compositions
$f'p'$ and $rh'$ take values in the same relative Hom space, that of
maps from the deforming $W$ to $Y$. The inverse image of the diagonal
under the pair of compositions parametrizes the commutative diagrams.
We denote the resulting analytic germ at $(p,h,f)$ by $H$.

\noindent\textit{Step 3 (formal to analytic).}
Each diagram of order $\ell$ gives a map to $H$ from the
corresponding Artin base. Indeed, miniversality first classifies the two
spaces, and the relative Hom spaces then classify the three arrows.
Under projection to the two miniversal bases, the tangent maps are
the classes in \eqref{eq:diagram-ks}.

To obtain a formal map with these tangent maps, embed $H$ in a smooth
germ with equations $F_1,\ldots,F_a$. Write $y(t)$ for a tuple of
series with zero constant term. The coefficients of $F_i(y(t))=0$
and the two conditions on the first jet give countably many polynomial
equations over a countable subfield $k\subset\mathbf C$. Each finite
subsystem has a solution from a sufficiently high Artin jet, so the
coefficient equations generate a proper ideal in the polynomial ring
over $k$. The fraction field of the quotient by any prime containing
this ideal has at most countable transcendence degree over $k$.
It therefore embeds in $\mathbf C$ over $k$, giving a formal solution
$\widehat y(t)$ with the required first jet. Artin approximation
\cite[Theorem~1.2]{Artin} gives a convergent solution of $F_i(y(t))=0$
congruent to $\widehat y(t)$ modulo $\mathfrak m^2$. The pullback of the
diagram over $H$ is commutative and has the two Kodaira--Spencer maps
in \eqref{eq:diagram-ks}.

\noindent\textit{Step 4 (modifications and connected fibers).}
To see that $p_t$ is a modification, choose a smooth point $x\in X$
over which $p$ is an isomorphism. By the inverse function theorem, $p_{\Delta^N}$ is an isomorphism on a
neighborhood of the unique point over $x$. Properness gives a
neighborhood of $x$ whose entire preimage lies in this open set. Thus every nearby $p_t$ is an
isomorphism over a nonempty open subset of $X_t$. The spaces $W_t$ and
$X_t$ are connected by semicontinuity of $h^0(\mathcal O)$. Both are irreducible, because $W_t$ is smooth and $X_t$ is normal by local triviality. The proper image of $W_t$ contains an open set in
$X_t$ and hence equals $X_t$. Being an isomorphism over that open set, $p_t$ is bimeromorphic. The same argument on the total spaces
shows that $p_{\Delta^N}$ is a modification.

Finally choose a regular value $b$ of $h$ in the isomorphism locus of
$r$. Then $h^{-1}(b)=(fp)^{-1}(r(b))$ is connected because $p$ and $f$
are proper with connected fibers. After shrinking around $(b,0)$, the
map $h_{\Delta^N}$ is a proper surjective submersion over a product $V\times \Delta^N$
with $r$ an isomorphism over $r(V)$. By Ehresmann's theorem, every fiber over $V\times \Delta^N$ is diffeomorphic
to the connected fiber $h^{-1}(b)$. In particular the proper image
$h_t(W_t)$ contains $V$ and hence is all of $B$. The diagram now gives
surjectivity of $f_t$ and, for $b'\in V$, the equality $f_t^{-1}(r(b'))=p_t(h_t^{-1}(b'))$, so the fibers of $f_t$ over $r(V)$ are connected and the finite map in the Stein factorization of $f_t$ has generic degree one. As $Y$ is normal, this finite map is an isomorphism, which gives the assertions over all of $Y$.
\end{proof}

\section{The relative Hodge equation and Moishezon approximation}\label{sec:relative-hodge}

Throughout this section $\pi:\,\mathcal W\to\Delta^N$ is a proper holomorphic
submersion with connected fibers. A marking identifies $H^2(W_t,\mathbf R)$ with
$H^2(W_0,\mathbf R)$. Let $h:\,\mathcal W\to B$ be a holomorphic map
to a fixed smooth connected compact Moishezon manifold. We write
$h_t$ for its restriction to $W_t$. A rational class whose edge image
comes from $B$ determines local holomorphic line bundles over $B$.
Their restrictions to the fibers of $h_t$ control bigness. A determinant
construction cancels the discrepancy on overlaps and gives a line bundle
on $W_t$.

\subsection{A line bundle from a class modulo pullbacks}

For a real $(1,1)$-form $\theta$ on a $d$-fold $C$, the locus
$C(\theta,\leq1)$ consists of the points where $\theta$ is nondegenerate
and has at most one negative eigenvalue. When $C$ is compact and connected and $\theta$
is the normalized curvature of a line bundle, the inequality
$\int_{C(\theta,\leq1)}\theta^d>0$ implies that the line bundle is big,
by Demailly's strong holomorphic Morse inequalities
\cite[Theorem~0.1(b), (0.7) and Theorem~0.8(a)]{DemaillyMorse}.

\begin{lemma}\label{lem:relative-morse}
Let $g:\, W\to B$ be a surjective holomorphic map from a connected compact
complex manifold to a smooth connected compact Moishezon manifold. Let
$\theta$ be a smooth closed real $(1,1)$-form on $W$ and $\Gamma$ a
smooth closed real two-form on $B$ such that $[\theta+g^*\Gamma]$ is
rational. Suppose that a regular fiber of $g$ has a connected component
$C$ of dimension $d>0$ satisfying
\[
              \int_{C(\theta|_C,\leq1)}(\theta|_C)^d>0 .
\]
Then $W$ is Moishezon.
\end{lemma}

\begin{proof}
\noindent\textit{Step 1 (line bundles over coordinate balls).}
For some integer $m>0$, the class $m[\theta+g^*\Gamma]$ is integral and
hence is the first Chern class of a smooth Hermitian line bundle on $W$.
Adjusting a unitary connection on this bundle by an imaginary-valued
one-form gives a connection $\nabla$ with normalized curvature
$m(\theta+g^*\Gamma)$. On a coordinate ball
$U_i\subset B$ there is a real primitive $\lambda_i$ of $\Gamma$. The
connection $\nabla+2\pi im\,g^*\lambda_i$ has normalized curvature
$m\theta$. Its $(0,1)$ part thus defines a holomorphic line bundle $L_i$
on $g^{-1}U_i$. On double overlaps,
\[
 L_i\simeq L_j\otimes g^*M_{ij},
\]
where the trivial smooth line $M_{ij}$ has the holomorphic structure
defined by the flat connection $d+2\pi im(\lambda_i-\lambda_j)$. Addition
of the connection forms induces compatible isomorphisms
$M_{ij}\otimes M_{jk}\simeq M_{ik}$ on triple overlaps.

Over a small ball $U\subset U_i$ of regular values centered at $g(C)$,
local differentiable triviality extends $C$ to a family of connected
components $C_b$ of $g^{-1}(b)$. The integrand of
the Morse integral extends continuously by zero where an eigenvalue
vanishes. After shrinking $U$, the integral therefore stays positive
on each $C_b$. The normalized curvature of $L_i|_{C_b}$ is
$m\theta|_{C_b}$, so the Morse inequalities make $L_i|_{C_b}$ big.

\noindent\textit{Step 2 (descent of a fiberwise big line bundle).}
We first find an exponent $k$ for which $g_*L_i^k$ has positive
generic rank. For each positive integer $j$, Grauert's theorem gives a dense
open subset of $U$ on which $g_*L_i^j$ is locally free and its fibers
are the spaces of sections of $L_i^j$ on the fibers of $g$. The
exceptional sets are proper analytic subsets, so by Baire's theorem
we can choose $b$ where base change holds for every $j$. Bigness on $C_b$ gives
$k>0$ with a nonzero section of $L_i^k|_{C_b}$. It extends by zero on the other components to a nonzero section
on $g^{-1}(b)$. By base change at $b$, $g_*L_i^k$ has
positive generic rank. For this fixed $k$, the projection formula
identifies $g_*L_i^k$ with $(g_*L_j^k)\otimes M_{ij}^k$ on overlaps. Since the base
is connected, these direct images have the same generic rank $e>0$.

To see that $g_*L_i^k$ is torsion-free, recall that the submersion points
of $g$ are dense in $W$ because $g$ is dominant and $W$ is connected. A nonzero
holomorphic function on a connected open set in the base therefore
pulls back to a function nonzero on a dense open subset of its
preimage. Any section of $L_i^k$ annihilated by this pullback vanishes on that
dense open set and hence throughout its domain.
Since $B$ is smooth, $\det(g_*L_i^k)=\bigl(\bigwedge^e(g_*L_i^k)\bigr)^{**}$ is invertible.
The transition isomorphisms for their determinants are
\begin{equation}\label{eq:determinant-twist}
             \det(g_*L_i^k)\simeq\det(g_*L_j^k)\otimes M_{ij}^{ke}.
\end{equation}
The factor $g^*M_{ij}^{ke}$ in $L_i^{ke}$ cancels by
\eqref{eq:determinant-twist}. Hence the bundles
$L_i^{ke}\otimes g^*\bigl(\det(g_*L_i^k)^{-1}\bigr)$ glue to a line bundle $N$ on $W$.
Their gluing maps satisfy the cocycle identity by functoriality of the
determinant. For every $b\in U$, the determinant pulls back to the
constant line with fiber $\det(g_*L_i^k)|_b$ on $C_b$. Since $L_i|_{C_b}$
is big throughout $U$, so is $N|_{C_b}$.

\noindent\textit{Step 3 (meromorphic functions on the total space).}
Take a modification $B'\to B$ with $B'$ smooth and projective. Resolving the main component of $W\times_B B'$
defines $p:\, W'\to W$ and $g':\, W'\to B'$. We take the resolution
to be an isomorphism over the open set where $B'\to B$ is an isomorphism.
This open set meets the ball $U$ of regular values. Choose a point $b$
in the intersection where formation of $g'_*((p^*N)^\ell)$ commutes
with base change for every $\ell>0$, again avoiding a countable union
of proper analytic subsets. The modification is an isomorphism over $b$, so $(p^*N)|_{C_b}$ is
big. We may therefore choose $\ell>0$ so that the sections of
$(p^*N)^\ell|_{C_b}$ define a generically finite meromorphic map on $C_b$.

By GAGA and Serre's theorem we can choose an ample line bundle $A$ on
$B'$ such that $g'_*((p^*N)^\ell)\otimes A$ is globally generated.
Put $L=(p^*N)^\ell\otimes g'^*A$. Global generation and base change
at $b$ give the first surjection below. Extension by zero on the other
components of $W'_b$ gives the second.
\[
 H^0(W',L)\twoheadrightarrow H^0(W'_b,L|_{W'_b})\twoheadrightarrow
 H^0(C_b,L|_{C_b}).
\]
The restriction of $\Phi_{|L|}$ to $C_b$ thus has rank $d$ at a
general point $x\in C_b$. At this point $\ker dg'_x=T_xC_b$, and
$d\Phi_{|L|}$ is injective on this kernel. The product map
$(g',\Phi_{|L|})$ therefore has rank $\dim W'$ at $x$ and is
generically finite onto its image. The image of its compact graph in the product of $B'$ and a projective
space is analytic, hence projective by Chow's theorem. It follows that
$W'$ and its bimeromorphic image $W$ are Moishezon.
\end{proof}

\subsection{Relative Moishezon approximation}\label{subsec:edge-map-density}

We assume that $h^{0,2}(W_t)$ is constant and that pullback from $B$
has constant rank. By Grauert's theorem, $R^2\pi_*\mathcal O_{\mathcal W}$
is a vector bundle with fiber $H^2(W_t,\mathcal O_{W_t})$.

\begin{definition}[Relative Hodge equation]
Let $\mathcal E$ be the cokernel of the pullback map
\[
 H^2(B,\mathcal O_B)\otimes\mathcal O_{\Delta^N}
 \longrightarrow R^2\pi_*\mathcal O_{\mathcal W}.
\]
It is a vector bundle of rank $r$ with fibers
$\mathcal E_t=H^2(W_t,\mathcal O_{W_t})/h_t^*H^2(B,\mathcal O_B)$.
For a flat real class $\alpha$, the edge map followed by projection
defines a holomorphic section $R_\alpha$ of $\mathcal E$ via
\[
 R^2\pi_*\mathbf C\longrightarrow R^2\pi_*\mathcal O_{\mathcal W}
 \longrightarrow \mathcal E .
\]
The relative Hodge equation is $R_\alpha(t)=0$.
\end{definition}

\begin{theorem}[First-order criterion for relative Moishezon approximation]\label{thm:relative-density}
Assume that $H^2(W_0,\mathbf R)\to \mathcal E_0$ is surjective, and take $\Delta^N$
small enough that $\alpha\mapsto R_\alpha(t)$ is surjective over $\mathbf R$
for every $t\in\Delta^N$. Suppose a regular fiber of $h_0$ has a connected
component $C$ of dimension $d>0$ and a smooth closed real $(1,1)$-form
$\theta$ on $W_0$ satisfies
\begin{equation}\label{eq:rel-morse}
                  \int_{C(\theta|_C,\leq1)}(\theta|_C)^d>0.
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $r=0$, every fiber near $0$ is Moishezon.
\item Suppose $r>0$. If for some $t\in\Delta^N$ and some flat real class
$\alpha$ one has
\begin{equation}\label{eq:relative-rank}
 R_\alpha(t)=0,\qquad d_tR_\alpha:T_t\Delta^N\longrightarrow \mathcal E_t
 \quad\text{surjective},
\end{equation}
then the Moishezon parameters are dense in a neighborhood of $0$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first compute when the incidence space projects submersively to real
cohomology. We then show that the Morse inequality defines an open
set in the incidence space near $(0,[\theta])$.

\noindent\textit{Step 1 (the differential of the incidence projection).}
The incidence space
\begin{equation}\label{eq:relative-incidence}
 I=\{(t,\alpha)\in\Delta^N\times H^2(W_0,\mathbf R):R_\alpha(t)=0\}
\end{equation}
is the kernel of the surjective real-analytic bundle map
$(t,\alpha)\mapsto R_\alpha(t)$, hence is a real-analytic vector bundle
over $\Delta^N$. Let $P:I\to H^2(W_0,\mathbf R)$ be the projection.
Since $R_\alpha(t)=0$ on $I$, the differential $d_tR_\alpha$ there is
independent of the choice of holomorphic frame for $\mathcal E$. At $(t,\alpha)\in I$
a vector $(v,\beta)$ is tangent to $I$ exactly when
\[
 d_tR_\alpha(v)+R_\beta(t)=0 .
\]
Thus $\beta$ lies in the image of $dP_{(t,\alpha)}$ precisely when
$-R_\beta(t)$ lies in the image of $d_tR_\alpha$. As $\beta$ runs through
the real cohomology, $R_\beta(t)$ runs through $\mathcal E_t$. Complex
linearity of $d_tR_\alpha$ therefore gives
\begin{equation}\label{eq:relative-incidence-rank}
 dP_{(t,\alpha)}\text{ is surjective over }\mathbf R
 \quad\Longleftrightarrow\quad
 d_tR_\alpha:T_t\Delta^N\to \mathcal E_t\text{ is surjective over }\mathbf C.
\end{equation}

\noindent\textit{Step 2 (openness of the Morse inequality).}
On $I$ the edge image of $\alpha$ lies in $h_t^*H^2(B,\mathcal O_B)$.
The pullback map onto its image subbundle admits a smooth right inverse,
which lifts the edge image to a class on $B$.
At $(0,[\theta])$ the edge image is zero, so its lift is zero as well. The manifold $B$ is smooth and Moishezon, so it satisfies the $\partial\bar\partial$-lemma \cite[(5.22)--(5.23)]{DGMS}.
We may therefore represent the lift by a closed $(0,2)$-form $\eta$ depending
smoothly and linearly on the lifted class. The real class
$\alpha-h_t^*[\eta+\bar\eta]$ then has zero edge image. In a differentiable trivialization of $\mathcal W$ we can choose a
smoothly varying closed real representative $\Omega$ of this class.
In the marking, adding the fixed exact form
$\theta-\Omega_{0,[\theta]}$ makes the representative at $(0,[\theta])$
equal to $\theta$.

On $W_t$ the form $\Omega^{0,2}$ is $\bar\partial_t$-exact. The Green operator
$G_t$ in bidegree $(0,2)$ for a smooth family of Hermitian metrics depends
smoothly on $t$ by constancy of $h^{0,2}$. Set
\[
 \psi=\bar\partial_t^*G_t\Omega^{0,2},\qquad
 \theta_{t,\alpha}=\Omega-d(\psi+\bar\psi).
\]
We have $\bar\partial_t\psi=\Omega^{0,2}$ since $\Omega^{0,2}$ is
exact, and conjugation removes the $(2,0)$-part as well. The resulting
closed real form $\theta_{t,\alpha}$ has type $(1,1)$ and satisfies
$\alpha=[\theta_{t,\alpha}+h_t^*(\eta+\bar\eta)]$. At
$(0,[\theta])$ we have $\Omega=\theta$ and $\psi=0$, so its value
there is $\theta$.

Write $b=h_0(C)$. Since $b$ is a regular value of $h_0$, the proper
map $(\pi,h)$ is a submersion above a neighborhood of $(0,b)$.
Ehresmann's theorem extends $C$ to a smooth family of connected
components $C_t\subset h_t^{-1}(b)$. The Morse integrand is continuous when extended by zero across the locus of degenerate forms, so the strict inequality
\eqref{eq:rel-morse} holds on an open neighborhood $I^+\subset I$ of
$(0,[\theta])$. Each nearby $h_t$ is a submersion near $C_t$, so its
image contains a nonempty open subset of $B$. By properness the image
is analytic, so it equals the connected manifold $B$.
Lemma~\ref{lem:relative-morse} now shows that $W_t$ is Moishezon whenever
$(t,\alpha)\in I^+$ and $\alpha$ is rational.

\noindent\textit{Step 3 (rational classes).}
For $r>0$, conditions \eqref{eq:relative-rank} and
\eqref{eq:relative-incidence-rank} give a point of $I$ at which $dP$ is
onto. The vector
bundle $I$ over $\Delta^N$ is connected, so the critical locus of $P$,
a proper real-analytic subset of $I$, has empty interior. Every nonempty
open subset $U\subset I^+$ therefore contains a submersion point of $P$,
and $P(U)$ contains an open ball in $H^2(W_0,\mathbf R)$, hence a rational
class. The pairs $(t,\alpha)$ with $\alpha$ rational are therefore dense
in $I^+$. Projecting $I^+$ to $\Delta^N$ gives an open neighborhood of $0$
in which the Moishezon parameters are dense.

For $r=0$, the incidence space in \eqref{eq:relative-incidence} is $\Delta^N\times H^2(W_0,\mathbf R)$. Over each
$t$ in the projection of $I^+$ to $\Delta^N$, the fiber of $I^+$ contains a nonempty open subset of
$H^2(W_0,\mathbf R)$ and hence a rational class, so every such $W_t$ is
Moishezon.

\end{proof}

When $B$ is a point and $W_0$ is K\"ahler, taking $t=0$ and
$\alpha=[\theta]$ a K\"ahler class recovers Green's infinitesimal criterion in the form stated by Voisin
\cite[Proposition~5.20]{VoisinII}. Buchdahl used it for compact
K\"ahler surfaces \cite[Proposition~1]{Buchdahl}. Lin records Graf's
finite-group version \cite[Theorem~2.9 and the preceding paragraph]{Lin},
and Chen studied Moishezon deformations in Fujiki's class $\mathcal C$
\cite{Chen}.

The hypothesis that $B$ is Moishezon matters even when $r=0$.
For $\mathbf P^1\times T\to T$ with $T$ a nonprojective complex torus,
all of $H^{0,2}$ comes from $T$, and a K\"ahler form is positive on each
fiber. A projective manifold surjecting onto $T$ would induce a
surjection from its Albanese variety onto $T$. A quotient torus of an
abelian variety is projective, so no such projective manifold exists.
In particular $\mathbf P^1\times T$, which is K\"ahler, cannot be Moishezon.

\section{Proof of the approximation theorem}\label{sec:completion}

\subsection{Projective fibers in the deformation space}

We first apply Theorem~\ref{thm:relative-density} to the smooth model
$W$ in Proposition~\ref{prop:diagram}. The two hypotheses to check are
surjectivity of the relative period differential and positivity on a
general fiber over $B$.

Fix $m>0$ and an ample line bundle $A$ on $Y$ such that
$\omega_X^{[m]}\simeq f^*A$. When $\dim X=\dim Y$, the Iitaka morphism is bimeromorphic since its
fibers are connected. Thus $X$ is Moishezon, and its K\"ahler structure
and rational singularities imply projectivity by Namikawa's criterion
\cite[Theorem~1.6]{Nam}. For the constant family over $\Delta$, the Iitaka morphism is
$f\times\mathrm{id}_\Delta$. Its pullback of $\operatorname{pr}_Y^*A$
is the relative pluricanonical bundle in degree $m$.

Suppose now that $\dim X>\dim Y$. In the diagram of
Proposition~\ref{prop:diagram}, the compact K\"ahler manifold $W$
remains K\"ahler under small deformations. Its Hodge numbers are therefore
locally constant. The maps $h_t:\,W_t\to B$ induce the same pullback on
marked cohomology, so $h^*H^{0,2}(B)$ stays of type $(0,2)$.
For every $\beta\in H^{0,2}(W)$ the real class $\beta+\bar\beta$ has edge
image $\beta$. Hence the real edge map surjects onto
$\mathcal E_0=H^{0,2}(W)/h^*H^{0,2}(B)$.

The form $p^*\omega$ is closed and of type $(1,1)$ on $W$, so
$R_{p^*[\omega]}(0)=0$. To compute its derivative in a parameter direction
$v$, represent the Kodaira--Spencer class
$\kappa_{\mathcal W/\Delta^N,0}(v)$ by a $\bar\partial$-closed tensor $\mu$.
In a differentiable trivialization, a vector $\bar u$ of type $(0,1)$
deforms along $t=\tau v$ as $\bar u-\tau\mu(\bar u)$ to first order.
Evaluating the fixed form $p^*\omega$ on two such vectors gives
$-\tau\,i_\mu(p^*\omega)$ to first order, where
$i_{\xi\otimes w}=\xi\wedge i_w$. Since
$\bar\partial\mu=\bar\partial(p^*\omega)=0$, the form
$i_\mu(p^*\omega)$ is $\bar\partial$-closed. The edge image vanishes
at the center. With the sign convention of \eqref{eq:relative-linear-term},
the derivative on the quotient satisfies
\begin{equation}\label{eq:main-period-differential}
 d_0(-R_{p^*[\omega]})(v)
   =[i_\mu(p^*\omega)]\bmod h^*H^{0,2}(B).
\end{equation}

In \eqref{eq:diagram-ks} the lifts $\widetilde\xi_{ij}(v)$ of
\eqref{eq:tangents} represent the Kodaira--Spencer class on $W$,
and $p^*\lambda_{jk}=i\partial p^*(\rho_j-\rho_k)$ is the potential cocycle for $p^*[\omega]$. On a
triple intersection these representatives satisfy
\[
 (p^*\lambda_{jk})\bigl(\widetilde\xi_{ij}(v)\bigr)
       =p^*\bigl(\lambda_{jk}(\xi_{ij}(v))\bigr).
\]
Thus the \v{C}ech--Dolbeault comparison identifies the contractions in the
$s$ and $z$ directions with the pullbacks of the two cup products in
\eqref{eq:vertical-period-cocycles}. Rational singularities give $p^*:\,H^2(X,\mathcal O_X)\simeq
H^2(W,\mathcal O_W)$. Under this isomorphism the two vertical
summands in \eqref{eq:leray-two} are spanned by the contractions just
computed. The remaining summand maps into $h^*H^{0,2}(B)$ because
$p^*f^*=h^*r^*$ in \eqref{eq:resolution-diagram}. Thus
\eqref{eq:main-period-differential} is surjective.

To verify the Morse inequality, let $U\subset W$ be the open set where
$p$ is an isomorphism over $X_{\rm reg}$ and $h$ is a submersion.
The image $h(U)$ contains a regular value $b$ of $h$ in the isomorphism
locus of $r$. On a
component $C$ of $h^{-1}(b)$ meeting $U$, the form $p^*\omega|_C$ is
semipositive and is positive on the nonempty open set $C\cap U$.
Hence $(p^*\omega|_C)^{\dim C}$ is nonnegative everywhere and
positive on $C\cap U$. The strict Morse inequality
\eqref{eq:rel-morse} follows for $p^*\omega$.

Theorem~\ref{thm:relative-density} now gives dense Moishezon parameters
near $0$ if $\dim \mathcal E_0>0$. If $\mathcal E_0=0$, every nearby $W_t$ is Moishezon. Whenever $W_t$ is Moishezon, so is $X_t$, since $p_t$ is a
modification. Local analytic triviality preserves klt singularities. Since $X$ has
rational singularities, the locally trivial family is weakly K\"ahler after
shrinking $\Delta^N$ \cite[Theorem~6.3]{Bin}, \cite[proof of Corollary~4.3]{BGL}.
In particular each $X_t$ is K\"ahler. Namikawa's criterion now gives projectivity at each Moishezon parameter
\cite[Theorem~1.6]{Nam}. It remains to identify $f_t$ on every fiber.

\subsection{The pluricanonical bundle over the fixed Iitaka base}\label{subsec:fixed-base}

We now prove a descent statement for log canonical bundles. Let
$\pi:\,\mathcal X\to \Delta^N$ be a proper flat family over a polydisk.
Assume that $\mathcal X$ is normal and that the fibers are connected and
normal. On each $X_t$ we are
given an effective rational boundary $\Delta_t$ such that $(X_t,\Delta_t)$ is klt.
For a fixed $m>0$, we assume that $m(K_{X_t}+\Delta_t)$ is
integral Cartier and that a line bundle $L$ on $\mathcal X$ restricts to
$\mathcal O_{X_t}\bigl(m(K_{X_t}+\Delta_t)\bigr)$ on every fiber.

The family comes with maps $\mathcal W\xrightarrow{p}\mathcal X
\xrightarrow{F}Y\times \Delta^N$ over $\Delta^N$, where $Y$ is normal and projective.
For every fiber map $f_t$ of $F$, we assume that
$f_{t*}\mathcal O_{X_t}=\mathcal O_Y$. Both $p$ and its restrictions
$p_t$ to the fibers are modifications,
and $\mathcal W\to \Delta^N$ is smooth and proper with connected compact K\"ahler fibers.

\begin{proposition}\label{prop:fixed-base-descent}
If $L_0\simeq f_0^*A$ for an ample line bundle $A$ on $Y$, then, after
shrinking $\Delta^N$, there is a line bundle $\mathcal A$ on $Y\times \Delta^N$, ample
relative to $\Delta^N$, such that
\begin{equation}\label{eq:fixed-base-descent}
 L\simeq F^*\mathcal A,\qquad \mathcal A_0\simeq A,\qquad
 \mathcal A_t\otimes A^{-1}\in\operatorname{Pic}^0(Y).
\end{equation}
A positive power of $L$ is relatively generated, and $f_t$ is the Iitaka morphism
of $K_{X_t}+\Delta_t$ for all $t$.
\end{proposition}

\begin{proof}
Equality of Chern classes on the smooth fibers first determines the
Iitaka contraction of each $X_t$. This recovers a power of $L_t$ as a
pullback. To recover the prescribed degree $m$, we show that the
difference from $f_t^*A$ vanishes in the relative Picard torus modulo
classes from $Y$.

\noindent\textit{Step 1 (semiampleness on each fiber).}
The bundles $p^*L$ and $p^*F^*\operatorname{pr}_Y^*A$ agree on $W_0$. Their integral Chern
classes are locally constant under parallel transport in the smooth proper family $\mathcal W\to \Delta^N$, so
\begin{equation}\label{eq:fixed-chern-class}
 c_1(p_t^*L_t)=p_t^*f_t^*c_1(A)\qquad\text{in }H^2(W_t,\mathbf Z).
\end{equation}
Fix $t$. Blowups of $W_t$ along smooth centers resolve
the inverse image of the boundary and the exceptional locus of $p_t$.
This gives a log resolution $\rho:\,Z\to X_t$ with $Z$ compact K\"ahler.
By the $\partial\bar\partial$ lemma,
\eqref{eq:fixed-chern-class} gives $c_1(\rho^*(K_{X_t}+\Delta_t))=\rho^*f_t^*c_1(A)/m$ in real
Bott--Chern cohomology. A very ample power of $A$ gives this class a
semipositive representative of generic rank $\dim Y$. Its $(\dim Y)$th
power pairs positively with a complementary power of a K\"ahler form,
and its higher powers vanish. Thus $\rho^*(K_{X_t}+\Delta_t)$ is nef and has numerical
dimension $\dim Y$.

By separating the positive and negative parts of $K_Z-\rho^*(K_{X_t}+\Delta_t)$, we obtain
\begin{equation}\label{eq:fixed-discrepancy}
 K_Z+\Gamma=\rho^*(K_{X_t}+\Delta_t)+E .
\end{equation}
Here $E$ is effective and exceptional, $\Gamma$ is effective and includes the strict
transform of $\Delta_t$, and their supports have no common component. The union of
their supports is SNC and all coefficients of $\Gamma$ are less than one. The rational
line bundle $\tfrac1m \rho^*f_t^*A+E$ has the same real first Chern class as $K_Z+\Gamma$.
By Wang's comparison \cite[Corollary~5.9(a)]{WangIitaka},
\begin{equation}\label{eq:kodaira-dimension-lower-bound}
 \begin{aligned}
 \kappa(X_t,K_{X_t}+\Delta_t)&=\kappa(Z,K_Z+\Gamma)\\
 &\geq \kappa\!\left(Z,\tfrac1m \rho^*f_t^*A+E\right)\geq\dim Y.
\end{aligned}
\end{equation}
The equality in \eqref{eq:kodaira-dimension-lower-bound} follows from $\rho_*\mathcal O_Z(kE)=\mathcal O_{X_t}$ for
sufficiently divisible $k$, since $E$ is exceptional and $X_t$ is normal. The lower bound by $\dim Y$ follows by pulling back sections of powers of $A$
and multiplying them by the canonical section of the corresponding
multiple of $E$.

For the opposite bound, a nonzero section of $\rho^*L_t^k$ is
nonzero on a general smooth connected fiber of $f_t\circ\rho$.
There the bundle has vanishing first Chern class by
\eqref{eq:fixed-chern-class}. Every nonzero effective divisor has
positive K\"ahler degree, so the section has no zeros on that fiber.
Ratios of sections are therefore constant along general fibers. The
image of each pluricanonical map has dimension at most $\dim Y$.

The Kodaira and numerical dimensions are now both $\dim Y$, so the
log canonical divisor is quasi-nef and abundant in the sense of
\cite[Definitions~4.5--4.7]{FujinoKawamata}. The base-point-free theorem of
Nakayama \cite[Theorem~5.5]{Nakayama87}, as proved by Fujino
\cite[Theorem~4.8 and \S5.3]{FujinoKawamata}, applies to the klt pair
$(X_t,\Delta_t)$ in Fujiki's class $\mathcal C$ with divisor $H=2D_t$ and parameter $a=2$, where
$D_t=K_{X_t}+\Delta_t$. Indeed, $H$ is quasi-nef, $H-D_t=D_t$ is
quasi-nef and abundant, and $aH-D_t=3D_t$ has the same numerical
dimension and nonnegative Kodaira dimension. Hence $D_t$ is semiample.

\noindent\textit{Step 2 (identification of the contraction).}
Let $g:\,X_t\to T$ be the semiample contraction with
connected fibers and normal projective target $T$. For some integer
$e_t>0$ and some ample line bundle $A'$ on $T$, we have $L_t^{e_t}=g^*A'$. Taking Chern classes and applying \eqref{eq:fixed-chern-class} yields
\begin{equation}\label{eq:contractions-chern}
 p_t^*f_t^*c_1(A)=\tfrac{1}{e_t}p_t^*g^*c_1(A').
\end{equation}
Both $f_t\circ p_t$ and $g\circ p_t$ have connected fibers.
Indeed, $(p_t)_*\mathcal O_{W_t}=\mathcal O_{X_t}$, and both $f_t$ and
$g$ have connected fibers and normal targets. Let $C$ be a positive-dimensional
irreducible component of a fiber of $f_t\circ p_t$. On a compact K\"ahler
resolution of $C$, the Chern class identity \eqref{eq:contractions-chern} shows that the
pullback of a positive representative of $c_1(A')$ has class zero.
This semipositive form integrates to zero against a complementary power
of a K\"ahler form and hence vanishes. Thus $g\circ p_t$ is constant on
$C$, as it is on any point component. By connectedness, it is constant
on the whole fiber of $f_t\circ p_t$. Interchanging the two ample bundles
shows that $f_t\circ p_t$ is constant on each fiber of $g\circ p_t$.
The image of $(f_t\circ p_t,g\circ p_t)$ in $Y\times T$ is a
proper analytic graph. Its projections are finite and bimeromorphic,
hence isomorphisms since $Y$ and $T$ are normal. Under the resulting isomorphism $T\simeq Y$ we have $g=f_t$.

\noindent\textit{Step 3 (descent in the prescribed degree).}
For each $t$, we now have a power $L_t^{e_t}$ pulled back from $Y$.
To descend the bundle in degree $m$, consider
\begin{equation}\label{eq:fixed-picard-difference}
 J=p^*L\otimes p^*F^*\operatorname{pr}_Y^*A^{-1}.
\end{equation}

By \eqref{eq:fixed-chern-class}, $c_1(J_t)=0$ in $H^2(W_t,\mathbf Z)$
for every $t$, so $J$ represents a holomorphic section of
the relative Picard torus $\operatorname{Pic}^0(\mathcal W/\Delta^N)$. For $\pi_W:\,\mathcal W\to \Delta^N$
the exponential sequence identifies this torus with the quotient of
$R^1\pi_{W*}\mathcal O_{\mathcal W}$ by the image of $R^1\pi_{W*}\mathbf Z$.
By Hodge decomposition in degree one on the K\"ahler fibers and
Grauert's theorem, $R^1\pi_{W*}\mathcal O_{\mathcal W}$ is a vector
bundle and the image of $R^1\pi_{W*}\mathbf Z$ is a full lattice in it.

The fixed base contributes the constant subtorus $\operatorname{Pic}^0(Y)\times \Delta^N$.
Indeed, $\operatorname{Pic}^0(Y)$ is an abelian variety since $Y$ is
normal and projective \cite[Theorem~5.4]{KleimanPic}. Pullback defines a
holomorphic homomorphism to the relative torus, injective on each
fiber by the projection formula and
$(f_t\circ p_t)_*\mathcal O_{W_t}=\mathcal O_Y$. The induced map of Lie
algebras has constant rank. Fiberwise injectivity identifies the lattice
of $\operatorname{Pic}^0(Y)$ with the intersection of its Lie algebra
image with the relative lattice. The quotient
$\mathcal T=\operatorname{Pic}^0(\mathcal W/\Delta^N)/(\operatorname{Pic}^0(Y)\times \Delta^N)$ is therefore a holomorphic family of tori. We denote
by $s$ the image of $J$ in $\mathcal T$. At each $t$, the equation $s(t)=0$
means precisely that $J_t$ is pulled back from a bundle in $\operatorname{Pic}^0(Y)$. The prescribed isomorphism on the central fiber gives $s(0)=0$.
On each fiber the pullback formula for $L_t^{e_t}$ gives a line
bundle $H_t$ on $Y$ with
\begin{equation}\label{eq:fixed-picard-power}
                 J_t^{e_t}\simeq p_t^*f_t^*H_t .
\end{equation}
We claim that $H_t$ has degree zero on every irreducible curve
$C\subset Y$. Resolve a component of $(f_t\circ p_t)^{-1}(C)$ dominating
$C$ and let $u:\,V\to C^\nu$ be the induced map to its normalization.
The compact manifold $V$ is K\"ahler. For a K\"ahler form $\xi$ on $V$
and $d=\dim V-1$, the pushforward $u_*[\xi^d]$ is the positive volume
of a general fiber. Since $c_1(J_t)=0$, equation
\eqref{eq:fixed-picard-power} gives $u^*c_1(H_t|_{C^\nu})=0$.
Pairing with $[\xi^d]$ and using the projection formula gives
$\deg(H_t|_{C^\nu})=0$.

On the projective variety $Y$, some positive power $H_t^{d_t}$ of any
numerically trivial line bundle belongs to $\operatorname{Pic}^0(Y)$ \cite[Theorem~6.3]{KleimanPic}.
By \eqref{eq:fixed-picard-power}, $[d_t e_t]s(t)=0$ in $\mathcal T_t$ for every $t$.
Thus the zero loci of the sections $[j]s$, for integers $j\ge1$, are closed
analytic subsets covering $\Delta^N$. By Baire's theorem one of them has
nonempty interior. The identity theorem on the connected polydisk gives
$[j]s=0$ everywhere for this $j$. Consequently $s$ is a section of the
finite \'etale family $\mathcal T[j]\to\Delta^N$. Its coincidence locus with the zero
section is open and closed and contains $0$, so $s=0$ throughout $\Delta^N$.

Consequently $J$ gives a holomorphic map $\Delta^N\to\operatorname{Pic}^0(Y)$ taking $0$ to the
origin. Pulling back the Poincar\'e line bundle on $Y\times\operatorname{Pic}^0(Y)$ along this
family of classes gives a line bundle $\mathcal P$ on $Y\times \Delta^N$,
rigidified at a point of $Y$, with
$J_t\simeq p_t^*f_t^*\mathcal P_t$ for all $t$. Thus $J\otimes p^*F^*\mathcal P^{-1}$ is trivial on every fiber.
Since the fibers are compact and connected, its direct image $M$ under $\pi_W$
is a line bundle by Grauert's theorem, and evaluation gives
$\pi_W^*M\simeq J\otimes p^*F^*\mathcal P^{-1}$. Substitution in
\eqref{eq:fixed-picard-difference} gives
\[
 p^*L\simeq p^*F^*\mathcal A,\qquad
 \mathcal A=\operatorname{pr}_Y^*A\otimes\mathcal P\otimes\operatorname{pr}_{\Delta^N}^*M.
\]

Since $p_*\mathcal O_{\mathcal W}=\mathcal O_{\mathcal X}$, the projection
formula identifies $L$ with $F^*\mathcal A$. By construction
$\mathcal A_0\simeq A$ and $\mathcal A_t\otimes A^{-1}\in\operatorname{Pic}^0(Y)$. After
shrinking $\Delta^N$, $\mathcal A$ is relatively ample, and a sufficiently high
power of $L$ is relatively generated. The same projection formula and
$f_{t*}\mathcal O_{X_t}=\mathcal O_Y$ identify $H^0(X_t,L_t^k)$ with
$H^0(Y,\mathcal A_t^k)$ for every $k$, so a very ample power on $Y$
realizes $f_t$ as the Iitaka morphism of $K_{X_t}+\Delta_t$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Apply Proposition~\ref{prop:fixed-base-descent} to the family of
Proposition~\ref{prop:diagram} with the maps $p_{\Delta^N}$ and $f_{\Delta^N}$ and boundary $\Delta_t=0$.
The maps $p_t$ are modifications, $f_{t*}\mathcal O_{X_t}=\mathcal O_Y$,
and all nearby $W_t$ are K\"ahler. In a local product chart $U\times\Delta^N$ the relative reflexive
power $\omega_{\mathcal X/\Delta^N}^{[m]}$ is the pullback of
$\omega_U^{[m]}$. Indeed the chart is normal, and the identification
on $U_{\rm reg}\times\Delta^N$ extends by reflexivity. Since
$\omega_U^{[m]}$ is invertible, so is the relative reflexive power. Formation of this line bundle
commutes with restriction to the fibers and to disks in the base. We obtain
$\omega_{\mathcal X/\Delta^N}^{[m]}\simeq f_{\Delta^N}^*\mathcal A$ with $\mathcal A$ ample over $\Delta^N$, and $f_t$ is
the Iitaka morphism on every fiber.

If $N=0$, density gives projectivity of $X$ and the constant family
over $\Delta$ suffices. For $N>0$, we obtain a disk through $0$ by
interpolating projective parameters on a dense set. We can also
prescribe any finite jet at $0$. Let $g_0$ be a polynomial with
$g_0(0)=0$ representing the chosen jet of order $l$. On a small closed disk $\overline\Delta$ its image lies
in a coordinate ball around $0\in \Delta^N$, at distance at least $\varepsilon$
from the boundary. Fix a dense sequence of distinct points
$a_1,a_2,\ldots\in\Delta\setminus\{0\}$ and set
\[
 q_j(z)=z^{l+1}\prod_{i<j}(z-a_i),\qquad
 g_j(z)=g_{j-1}(z)+c_jq_j(z).
\]
Since $q_j(a_j)\ne0$, density gives a projective parameter $b_j$ so
close to $g_{j-1}(a_j)$ that $c_j=(b_j-g_{j-1}(a_j))/q_j(a_j)$ satisfies
$\sup_{\overline\Delta}|c_jq_j|<2^{-j}\varepsilon$.
The maps $g_j$ converge uniformly on $\overline\Delta$ to a map $g$
with values in the ball, holomorphic on $\Delta$. All later corrections
vanish at $a_j$, so $g(a_j)=b_j$. Every correction vanishes to order
$l+1$ at $0$, so $g$ has the prescribed jet. The pullback by $g$ has
projective fibers over the dense set $\{a_j\}$. For any other degree $m$ with $\omega_X^{[m]}\simeq f^*A$
and $A$ ample, Proposition~\ref{prop:fixed-base-descent} applies to the same disk
family after a further shrinking.
\end{proof}

\begin{corollary}\label{cor:kuranishi-polydisk}
Let $X$ be a connected compact K\"ahler manifold with semiample $K_X$, and let
$f:\,X\to Y$ be its Iitaka morphism. Put
\[
 N=h^1(Y,\mathcal V^1)+h^0(Y,\mathcal V^2).
\]
The reduced Kuranishi space $\operatorname{Def}(X)_{\mathrm{red}}$ contains a
smooth $N$-dimensional subgerm through $0$ on which $f$ extends with fixed
target $Y$. On a sufficiently small representative, each $f_t:\,X_t\to Y$
is the Iitaka morphism and the parameters with projective fiber are dense.
In particular, $N\geq 1$ if $X$ is nonprojective.
\end{corollary}

\begin{proof}
If $f$ is bimeromorphic, then $\mathcal V^1=\mathcal V^2=0$ and $X$ is
projective, so the origin suffices. Suppose $\dim X>\dim Y$.
The Kodaira--Spencer formula \eqref{eq:diagram-ks} on $X$
identifies the tangent classes with the cocycles
$\{\xi_{ij}(v)\}$. By \eqref{eq:vertical-period-cocycles},
contraction with $[\lambda]$ sends the $s$ and $z$ directions to the
chosen bases of the two relative summands in \eqref{eq:leray-two}.
The classifying map from $(\Delta^N,0)$ to $\operatorname{Def}(X)_{\mathrm{red}}$
therefore has injective differential. After a local embedding of the
Kuranishi space in a smooth space, the rank theorem identifies
$(\Delta^N,0)$ with a smooth subgerm. The proof of Theorem~\ref{thm:main}
gives the fixed Iitaka target and dense projective parameters on
$\Delta^N$ before restriction to a disk. If $N=0$, density gives
projectivity of $X$.
\end{proof}

\subsection{Pluricanonical sections in the approximating family}

Once $L$ descends to $Y\times \Delta^N$, a vanishing theorem on $Y$
computes $h^0(X_t,L_t^k)$ for $km>1$.

\begin{corollary}\label{cor:fixed-base-multiples}
Under the hypotheses of Proposition~\ref{prop:fixed-base-descent}, for every integer
$k\ge1$ with $km>1$ we have
\[
 H^i(Y,\mathcal A_t^k)=0\quad(i>0),\qquad
 h^0(X_t,L_t^k)=\chi(Y,A^k).
\]
For every $k\ge1$, the direct image $\pi_*L^k$ is locally free and commutes with
holomorphic base change. In particular every section of $L_t^k$ extends to a
neighborhood of $X_t$. If $L_0$ is generated by its global sections, $L$ is
relatively generated after shrinking $\Delta^N$.
\end{corollary}

\begin{proof}
For $km>1$, the required vanishing follows from a metric on the log
resolution. The endpoint $km=1$ will follow from Hodge theory.

Use the compact K\"ahler log resolution $\rho:\, Z\to X_t$
of $(X_t,\Delta_t)$ constructed in the proof of
Proposition~\ref{prop:fixed-base-descent}.
In \eqref{eq:fixed-discrepancy} the divisor $\lceil E\rceil$ is
effective and exceptional. Combining the discrepancy formula with the
fiber restriction of \eqref{eq:fixed-base-descent} gives the following
$\mathbf Q$-linear equivalence for the integral Cartier divisor $T$, in additive notation.
\begin{equation}\label{eq:fixed-nadel-divisor}
\begin{aligned}
 T&=km\,\rho^*(K_{X_t}+\Delta_t)+\lceil E\rceil-K_Z\\
  &\sim_{\mathbf Q}\frac{km-1}{m}\,\rho^*f_t^*\mathcal A_t+\Gamma+\lceil E\rceil-E .
\end{aligned}
\end{equation}
The divisor $\Gamma+\lceil E\rceil-E$ has SNC support and all coefficients in
$[0,1)$, since $\Gamma$ and $E$ have no common component. A Fubini--Study metric on
a very ample power of $\mathcal A_t$ pulls back, after taking its root,
to a smooth semipositive metric $g$ on $\rho^*f_t^*\mathcal A_t$. By \eqref{eq:fixed-nadel-divisor}, we can combine a power of $g$
with the divisor metric of a multiple of $\Gamma+\lceil E\rceil-E$ to obtain a
metric on a sufficiently divisible multiple of $T$. Taking the
corresponding root gives a singular Hermitian metric $h$ on
$\mathcal O_Z(T)$. Its multiplier
ideal is $\mathcal O_Z$, and its curvature current satisfies
\begin{equation}\label{eq:fixed-nadel-curvature}
 \sqrt{-1}\,\Theta_h\ \geq\ \frac{km-1}{m}\sqrt{-1}\,\Theta_g .
\end{equation}
The coefficient in \eqref{eq:fixed-nadel-curvature} is positive. Fujino's
Koll\'ar--Nadel vanishing theorem for the map from the compact K\"ahler
manifold $Z$ to the projective variety $Y$
\cite[Theorem~1.3]{FujinoKollarNadel} gives
$H^i(Y,(f_t\circ\rho)_*(\omega_Z\otimes\mathcal O_Z(T)))=0$ for $i>0$.
To identify the sheaf to which vanishing applies, use
\eqref{eq:fixed-nadel-divisor} and descent to write
\[
 \omega_Z\otimes\mathcal O_Z(T)
   \simeq\rho^*L_t^k\otimes\mathcal O_Z(\lceil E\rceil)
   \simeq \rho^*f_t^*\mathcal A_t^k\otimes\mathcal O_Z(\lceil E\rceil).
\]
As $\lceil E\rceil$ is effective and exceptional,
$\rho_*\mathcal O_Z(\lceil E\rceil)=\mathcal O_{X_t}$. Since
$f_{t*}\mathcal O_{X_t}=\mathcal O_Y$, the projection formula gives
$(f_t\circ\rho)_*(\omega_Z\otimes\mathcal O_Z(T))=\mathcal A_t^k$. It also identifies
$H^0(X_t,L_t^k)$ with $H^0(Y,\mathcal A_t^k)$. Thus
$h^0(X_t,L_t^k)=\chi(Y,\mathcal A_t^k)=\chi(Y,A^k)$ by constancy of the
Euler characteristic in the flat family on $Y\times \Delta^N$.

When $km=1$, the coefficient on the right of
\eqref{eq:fixed-nadel-curvature} vanishes. Here $k=m=1$
and $K_{X_t}+\Delta_t$ is integral. As $K_{X_t}$ is integral and the
coefficients of $\Delta_t$ lie in $[0,1)$, we have $\Delta_t=0$.
Rationality of the klt singularities gives
$(p_t)_*\omega_{W_t}=\omega_{X_t}\simeq L_t$, so
$h^0(X_t,L_t)=h^0(W_t,\omega_{W_t})$. This top Hodge number is
constant by Hodge decomposition, upper semicontinuity and constancy of the
Betti numbers in the smooth proper family $\mathcal W\to \Delta^N$ with
K\"ahler fibers.

For each $k\ge1$, the dimension $h^0(X_t,L_t^k)$ is therefore
independent of $t$. Since $\pi$ is flat, $L^k$ is flat over $\Delta^N$.
By the analytic cohomology and base change theorem, a finite complex
of locally free sheaves in nonnegative degrees represents $R\pi_*L^k$
locally on $\Delta^N$, compatibly with holomorphic base change. On each fiber the kernel of the first differential is
$H^0(X_t,L_t^k)$, so that differential has constant rank.
On the reduced base $\Delta^N$, a constant-rank differential
splits locally into an isomorphism and a zero map. Its kernel is a
subbundle, and this splitting persists under every holomorphic
pullback, including pullback to a nonreduced base.
Thus $\pi_*L^k$ commutes with base change and sections extend locally. If $L_0$ is
globally generated, base change makes $\pi^*\pi_*L\to L$
surjective along $X_0$. By properness the image of the support of its cokernel is
closed, giving relative generation on a neighborhood of $0$.
\end{proof}

The next statement treats degrees in which the log canonical multiple
is an integral Weil divisor and its sheaf may be only reflexive.
The argument uses local triviality of the pair to pass to a simultaneous
log resolution.
For smooth families over a disk $\Delta$ with K\"ahler total space, Liu and Wan
proved extension in every rounded degree for a relative simple normal
crossings boundary with coefficients in $[0,1)$ \cite[Corollary~1.2]{LiuWan}.
For a smooth proper family over a connected
base with connected compact K\"ahler fibers and a relative SNC boundary
$\Gamma$ with coefficients in $[0,1]$, Hu and Liu proved invariance of
$h^0(rK+\lfloor r\Gamma\rfloor)$ in every degree, together with base change
and extension of sections \cite[Theorem~1.1]{HuLiu}. We apply their theorem on
a simultaneous log resolution and compare the sheaves on the two spaces.

\begin{proposition}\label{prop:reflexive-plurigenera}
Let $\pi:(\mathcal X,\Delta)\to S$ be a proper, locally analytically
trivial family of pairs over a complex manifold. Suppose the fibers are
connected compact K\"ahler spaces, $\Delta$ is an effective rational
boundary, and $(X_t,\Delta_t)$ is klt for all $t$. If
$K_{\mathcal X/S}+\Delta$ is $\mathbf Q$-Cartier, then
for every integer $r\ge1$ such that $r\Delta$ is integral, the direct
image $\pi_*\mathcal O_{\mathcal X}\bigl(r(K_{\mathcal X/S}+\Delta)\bigr)$
is locally free and commutes with holomorphic base change. In particular, each
section of $\mathcal O_{X_t}\bigl(r(K_{X_t}+\Delta_t)\bigr)$ extends to a neighborhood of the
fiber.
\end{proposition}

Here $\mathcal O_{\mathcal X}\bigl(r(K_{\mathcal X/S}+\Delta)\bigr)$ is the rank-one
reflexive sheaf associated with the integral Weil divisor $r(K_{\mathcal X/S}+\Delta)$.

\begin{proof}
We work over a coordinate polydisk $\Delta^N\subset S$ centered at an arbitrary point of $S$. Choose a functorial projective log resolution $b:\,Z\to\mathcal X$ of
the pair. By functoriality for smooth maps, $b$ is the product of a
log resolution of the fiber with the identity on the base in each
local product chart. Thus $Z\to \Delta^N$ is smooth and proper with compact K\"ahler fibers, and the strict
transform of the boundary together with the exceptional divisor has relative SNC
support. For compatible canonical divisors we write
\[
 E=K_{Z/\Delta^N}-b^*(K_{\mathcal X/\Delta^N}+\Delta),\qquad \Gamma=(-E)_+ .
\]
Since the pair is klt, the coefficients of $\Gamma$ lie in $[0,1)$. For $r\Delta$ integral, we claim that
\begin{equation}\label{eq:resolved-log-pluricanonical}
 (b_t)_*\mathcal O_{Z_t}\bigl(rK_{Z_t}+\lfloor r\Gamma_t\rfloor\bigr)
       =\mathcal O_{X_t}\bigl(r(K_{X_t}+\Delta_t)\bigr).
\end{equation}
Indeed, at the generic point of each divisor on $X_t$ the two sheaves
agree, since the coefficients of $r\Delta_t$ are integral and $r\Gamma_t$ has the same coefficients on the strict transforms of the boundary components. Since the right-hand sheaf in \eqref{eq:resolved-log-pluricanonical} is
reflexive, this agreement in
codimension one gives the inclusion from left to right.

Conversely, let the meromorphic function $s$ represent a local
holomorphic section of
$\mathcal O_{X_t}\bigl(r(K_{X_t}+\Delta_t)\bigr)$, so that
$\operatorname{div}(s)+r(K_{X_t}+\Delta_t)\geq0$. We have
\begin{equation}\label{eq:pullback-section-divisor}
\begin{aligned}
 &\operatorname{div}(b_t^*s)+rK_{Z_t}+\lfloor r\Gamma_t\rfloor\\
 &\qquad= b_t^*\bigl(\operatorname{div}(s)+r(K_{X_t}+\Delta_t)\bigr)
    +r(E_t+\Gamma_t)-\{r\Gamma_t\}.
\end{aligned}
\end{equation}
On the right of \eqref{eq:pullback-section-divisor}, the pullback of the
effective $\mathbf Q$-Cartier divisor is effective, as is $E_t+\Gamma_t$.
Thus all coefficients on the left are integers greater than $-1$, proving
the reverse inclusion. By \eqref{eq:resolved-log-pluricanonical}, the invariance of
log plurigenera on $(Z,\Gamma)\to \Delta^N$ proved by Hu and Liu implies the
constancy of
$h^0\bigl(X_t,\mathcal O_{X_t}(r(K_{X_t}+\Delta_t))\bigr)$.

For base change, observe that in the local product charts of the pair, $\mathcal O_{\mathcal X}\bigl(r(K_{\mathcal X/\Delta^N}+\Delta)\bigr)$ is the
pullback of the reflexive sheaf on the fiber. It is therefore flat over $\Delta^N$
with fiber $\mathcal O_{X_t}\bigl(r(K_{X_t}+\Delta_t)\bigr)$. We may now apply the degree-zero
base-change argument in the proof of Corollary~\ref{cor:fixed-base-multiples}.
The direct image is a vector bundle whose formation commutes with every
holomorphic base change, and every section on a fiber extends locally.
\end{proof}

In the approximating family of Theorem~\ref{thm:main}, every reflexive
plurigenus is constant by Proposition~\ref{prop:reflexive-plurigenera}
with zero boundary. If $\mathcal O_{X_0}(mK_{X_0})$ is
invertible and generated by global sections, local triviality and properness give
invertibility of the relative sheaf near $X_0$. By base change the evaluation map is surjective along $X_0$.
The support of its cokernel has closed image in $\Delta$, disjoint from $0$.
After shrinking $\Delta$, the relative sheaf is therefore generated in the
prescribed degree $m$.

\section{The projective locus in the reduced Kuranishi space}
\label{sec:projective-locus}

\begin{proof}[Proof of Theorem~\ref{thm:projective-locus}]
The forms pulled back from the Iitaka base determine both the
projectivity criterion on each fiber and the target of the period
differential on the deformation space.

\smallskip
\noindent\textit{The pluricanonical system and the Hodge quotient.}
Choose $m>0$ such that $mK_X$ is globally generated. Shrink the
Kuranishi representative so that all its fibers are K\"ahler, and
pull back the family to a resolution of each reduced irreducible
branch. The pullback is a smooth proper family of connected compact
K\"ahler manifolds over a manifold. By \cite[Corollary~1.2]{HuLiu},
$h^0(X_t,mK_{X_t})$ is constant on each resolution. The constants
agree at the central fiber. Grauert's base change theorem on the
reduced base $S$ now gives a locally free direct image in degree
zero whose fibers are these spaces of sections. The cokernel of
evaluation has support disjoint from $X$ and proper over $S$.
After shrinking $S$, the same multiple $mK_{X_t}$ is generated on
every fiber. Its Iitaka image has dimension $k$, since for a
semiample bundle this dimension is the largest $j$ with
$c_1(K_{X_t})^j\ne0$, and $\eta=c_1(K_{X_t})$ is flat.

In the marked family the Betti numbers are constant. Upper
semicontinuity of the Hodge numbers and the K\"ahler decomposition
then give local constancy of each $h^{p,q}$. Grauert's theorem and the
relative Hodge filtration give Hodge bundles on the reduced base $S$.
Cup product by $\eta^{k-1}$ for $k\geq1$ respects the Hodge
decompositions with a shift of bidegree. Thus $C_{\mathbf C}$ is
preserved by the Hodge projections, whose restrictions to this fixed
space are continuous idempotents of locally constant rank. The Hodge
numbers of $C$ and $Q$ are therefore locally constant. Taking the
constant-rank image of $F^1H^2$ defines the holomorphic subbundle
$F^1Q$ on $S$, including its singular points. For $k=0$ the quotient
is the full weight-two structure.

\smallskip
\noindent\textit{Two-forms from the Iitaka base.}
Work on a single fiber. Suppress $t$, write $n=\dim X$, and let $f:X\to Y$ be the Iitaka
morphism. Resolve its graph over a smooth projective model $Y'$ by
$p:W\to X$ and $h:W\to Y'$, with $p$ an isomorphism over general
fibers of $f$. We claim that
\begin{equation}\label{eq:locus-horizontal}
               p^*C^{2,0}=h^*H^{2,0}(Y').
\end{equation}
Suppose $1\leq k<n$. A rescaled Fubini--Study form from a projective
embedding of $Y$ pulls back to a semipositive representative $\alpha$
of $\eta$ of rank $k$ above a dense open set of regular values. If
$[\sigma]\in C^{2,0}$ and $\omega$ is a K\"ahler form, then
\[
 \int_X \sigma\wedge\bar\sigma\wedge\alpha^{k-1}
                       \wedge\omega^{n-k-1}=0 .
\]
In a unitary coframe diagonalizing $\alpha$, the integrand is
nonnegative. Where $\alpha$ has rank $k$, any pair of indices containing a
vertical index leaves at least $k-1$ positive directions for
$\alpha^{k-1}$. The squared modulus of the corresponding coefficient
of $\sigma$ occurs with positive weight. The vanishing integral thus
forces $\sigma$ to annihilate every vertical vector on the regular
submersion locus.
Conversely, a horizontal two-form wedges to zero with $\alpha^{k-1}$
by degree on this open set, and hence everywhere.

Over general regular values of $h$, the closed horizontal form
$p^*\sigma$ is the pullback of a form $\beta$. Indeed, in submersion
coordinates horizontality eliminates the vertical differentials, and
closedness makes the remaining coefficients constant along each
connected fiber. Put $e=n-k$ and let $c>0$ be the
integral of $(p^*\omega)^e$ on a general fiber, constant there by
closedness. The current
\[
             c^{-1}h_*\bigl(p^*\sigma\wedge(p^*\omega)^e\bigr)
\]
is closed of bidegree $(2,0)$ on $Y'$. Its coefficients are holomorphic
distributions, hence holomorphic functions. Fiber integration identifies
the resulting holomorphic form with $\beta$ at the regular values,
so its pullback agrees with $p^*\sigma$ everywhere. Conversely a holomorphic two-form on $Y'$ pulls back to $W$
and descends to $X$ by bimeromorphic invariance of holomorphic forms.
The descended form is horizontal over the regular values, which proves
\eqref{eq:locus-horizontal}. For $k=0$ both sides are zero. For
$k=n>0$ the morphism $f$ is bimeromorphic and cup product kills
$H^{2,0}(X)$ by bidegree. Taking complex conjugates in
\eqref{eq:locus-horizontal} gives
$r=\dim Q_t^{0,2}=h^{0,2}(X_t)-h^{0,2}(Y_t')$.

\smallskip
\noindent\textit{Projectivity on a single fiber.}
An ample bundle on $X_t$ gives a rational class in $\mathcal K_t^Q$.
Conversely, suppose $q\in Q_{\mathbf Q}$ has a K\"ahler lift $a$ on
$X_t$. Rational lifts of $q$ are dense in $a+C_{\mathbf R}$.
For a sufficiently close rational lift $a'$, the component
$(a')^{1,1}$ has a K\"ahler representative $\theta$. Since $q$ has
type $(1,1)$, the other two components of $a'$ lie in $C_{\mathbf C}$.
By \eqref{eq:locus-horizontal} there is a closed real two-form
$\Gamma$ on $Y_t'$ with $p^*a'=[p^*\theta+h^*\Gamma]$.
For $k<n$ the form $p^*\theta$ is positive on a general fiber
of $h$. Lemma~\ref{lem:relative-morse} makes $W$ Moishezon, so the
K\"ahler manifold $X_t$ is projective. For $k=n$ projectivity follows
directly from the bimeromorphic Iitaka morphism. We have proved
\eqref{eq:projective-parameters}.

We will also use positivity for a varying real class. If $a$ is
K\"ahler at $b$, the $(1,1)$ component on $X_t$ of every flat real
class sufficiently close to $a$ is K\"ahler for $t$ near $b$.
Indeed, local stability of K\"ahler forms gives a continuous family
of K\"ahler metrics extending a representative of $a$
\cite[proof of Theorem~3.3]{HodgeII}. The harmonic representatives of
the projected classes then vary continuously and remain positive.
In particular, if $a$ lifts $q$, the $(1,1)$ projection of $a$
on every nearby fiber over $Z(q)$ still lifts $q$. Thus the locus
of K\"ahler lifts is relatively open in $Z(q)$.

\smallskip
\noindent\textit{Transversality and density.}
Let $b\in S_{\mathrm{reg}}$ and fix any K\"ahler lift $a$ of $q$
there. Apply the construction of Corollary~\ref{cor:kuranishi-polydisk}
for $X_b$ with the class $a$ and its own Iitaka morphism $f_b:X_b\to
Y_b$. By versality of the original Kuranishi family at $b$
\cite[Theorem~8(III)]{Catanese}, the resulting polydisk has a
classifying map to $(S,b)$, since its source is reduced. At its center,
contraction of the Kodaira--Spencer classes with $a$ spans
$H^{0,2}(X_b)/f_b^*H^2(Y_b,\mathcal O_{Y_b})$ by
\eqref{eq:vertical-period-cocycles} and the proof of that corollary.
On the resolved graph the pullback from $H^2(Y_b,\mathcal O_{Y_b})$
factors through $H^2(Y'_b,\mathcal O_{Y'_b})=H^{0,2}(Y'_b)$.
By the conjugate of \eqref{eq:locus-horizontal} the quotient above
therefore surjects onto $Q_b^{0,2}$.
At $b$, the absolute period section of $a$ vanishes. Thus the
differential of its projection $s_q$ is obtained by projecting the
absolute differential, whose negative is contraction with $a$
by \eqref{eq:main-period-differential}. Even after pullback to the
classifying polydisk, the differential of $s_q$ is therefore onto
$Q_b^{0,2}$. In particular $d_bs_q$ is onto on $T_bS$. The implicit function
theorem gives smoothness of $Z(q)$ and codimension $r$ at $b$.

At any $b\in S_{\mathrm{reg}}$, take a real K\"ahler class $a$ and
write $q$ for its image in $Q_{\mathbf R}$. On an $r$-dimensional
slice transverse to $Z(q)$, the implicit function theorem gives zeros
of $s_{q'}$ near $b$ for all $q'$ close to $q$. For real $q'$,
choose lifts close to $a$. At a zero, their $(1,1)$ parts are
K\"ahler lifts of $q'$ by openness of positivity. Taking rational
$q'\to q$ in \eqref{eq:projective-parameters} gives projective points
arbitrarily close to $b$. The regular points lying on a single branch
are dense in that branch, hence projective points are dense on every
component. On a regular open set of dimension $d$, each nonempty
positive piece in \eqref{eq:projective-parameters} is smooth of
dimension $d-r$. Their countable union has real Hausdorff dimension
at most $2(d-r)$. This gives the dimension bound for an analytic germ
of projective parameters and the asserted measure-zero conclusion. When $r=0$, $Q_{\mathbf R}$ is entirely of type
$(1,1)$, and the image of the K\"ahler cone is open in this space
and contains a rational class at every point.
\end{proof}

\begin{proposition}\label{prop:polarized-components}
On a small marked Stein representative $S$, let $Z_a$ be the locus
where $a\in H^2(X,\mathbf Z)/\mathrm{tors}$ has type $(1,1)$.
The projective locus is the union, over all $a$, of the irreducible
components of $Z_a$ on which $a$ is K\"ahler at some point.
\end{proposition}

\begin{proof}
Give the component $D$ its reduced structure and denote the
restricted family by $\pi_D:\mathcal X_D\to D$. The differentiable
trivialization of the Kuranishi family extends an integral lift of $a$
to $\mathcal X_D$. Since $D$ is a closed analytic subspace of a Stein
space, Leray and Cartan's theorem~B give
\[
 H^2(\mathcal X_D,\mathcal O_{\mathcal X_D})
     \simeq H^0(D,R^2\pi_{D*}\mathcal O_{\mathcal X_D}).
\]
Since $h^{0,2}$ is constant and $D$ is reduced,
$R^2\pi_{D*}\mathcal O_{\mathcal X_D}$ is locally free and its
formation commutes with passage to a fiber. The section corresponding
to the integral class has value $a_{\mathbf C}\bmod F^1$ on each
fiber and hence vanishes throughout $D$. The exponential sequence gives a line
bundle $L$ with the chosen Chern class. At a polarizing
point $b$ the restriction $L_b$ is ample. For each sufficiently large
$m$, Serre vanishing at $b$, semicontinuity, and constancy of the
holomorphic Euler characteristic give
$h^0(X_t,L_t^m)=\chi(X_b,L_b^m)$ on an open neighborhood of $b$.
For each such $m$, the locus where $h^0(X_t,L_t^m)$ is at least
$\chi(X_b,L_b^m)$ is closed analytic by Grauert's theorem. Since
the locus contains a nonempty open subset of the irreducible space
$D$, the bound holds throughout $D$. The Hilbert polynomial of the
ample bundle $L_b$ has degree $\dim X$ and positive leading coefficient. Thus $L_t$ is big and the K\"ahler manifold $X_t$ is
projective for every $t\in D$. Conversely, any ample class selects a
component through the given projective point. The union is taken on
one common representative before passing to the germ at the center.
\end{proof}

\subsection*{The equation on a prescribed deformation}
Choose the adapted weight-two frame of \cite[Theorem~1.2 and \S5, (71)]{HodgeII}.
For a flat real class $a$ write its coordinates in the central Hodge
decomposition as $(u,v,\bar u)$, with $v$ real. The absolute period
section $a_{\mathbf C}\bmod F^1H^2(X_t,\mathbf C)$ has coordinates
\begin{equation}\label{eq:full-period-coordinate}
 \bar u-v\Phi^{(1,2)}(t)
 -u\bigl(\Phi^{(0,2)}(t)-\Phi^{(0,1)}(t)\Phi^{(1,2)}(t)\bigr).
\end{equation}
For any lift $a$ of $q$, the projection of \eqref{eq:full-period-coordinate}
to $Q_{\mathbf C}/F^1Q_t$ gives $s_q(t)$. The quotient section is
intrinsic on the reduced base and allows $a$ to have arbitrary type at
the central fiber.

For a central real $(1,1)$-class $a$ with harmonic representative
$\widetilde a$, the coordinates in \eqref{eq:full-period-coordinate}
reduce to the coordinates of
\[
 -\Bigl[\mathbb H\Bigl(i_{\phi(t)}
       \bigl(I+\bar\partial^*G\partial\,i_{\phi(t)}\bigr)^{-1}
       \widetilde a\Bigr)\Bigr]
\]
by \cite[Theorem~1.2, (23)]{HodgeII}. Here $\phi(t)$ is the Beltrami
differential, $G$ is the $\bar\partial$-Green operator of the central
K\"ahler metric, and $\mathbb H$ is harmonic projection. The inverse operator gives the terms of all orders on a prescribed
deformation.

\begin{proposition}\label{prop:period-contact}
Let $g:(T,0)\to(S,b)$ be a holomorphic map from a smooth germ of
dimension $r>0$. Suppose that $q\in\mathcal K_b^Q$ and that $g^*s_q$
has an isolated zero of length $\mu$ at $0$. There are neighborhoods
$U$ of $0$ in $T$ and $V$ of $q$ in $Q_{\mathbf C}$, and a proper
analytic subset $D\subset V$, such that for each
$q'\in Q_{\mathbf Q}\cap(V\setminus D)$ the equation $g^*s_{q'}=0$
has exactly $\mu$ simple zeros in $U$. The fiber $X_{g(t)}$ is
projective at every one of these zeros.
\end{proposition}

\begin{proof}
Allow the class $q'$ to vary in
$Q_{\mathbf C}$. The incidence $g^*s_{q'}(t)=0$ in
$T\times Q_{\mathbf C}$ is the total space of $g^*F^1Q$, smooth of
dimension $\dim_{\mathbf C}Q_{\mathbf C}$. Projection to the class
space has isolated fiber germ at $(0,q)$, so it is finite there. The local fiber algebra is $\mathcal O_{T,0}$ modulo the components of $g^*s_q$, so its length is $\mu$.
The finite map is flat by miracle flatness, since its source and
target are smooth of the same dimension. The degree is the length
$\mu$ of the central fiber. Over the complement of its branch locus
the projection is a covering of degree $\mu$. The proper complex
analytic branch locus has empty interior in the real form
$Q_{\mathbf R}$, so rational classes avoiding it are dense near $q$.
Choose a real lift of each such $q'$ near a K\"ahler lift of $q$.
At each zero the $(1,1)$ projection of the lift remains K\"ahler
and maps to $q'$. Projectivity follows from
\eqref{eq:projective-parameters}.
\end{proof}

At a smooth positive zero with $\dim_b S>r>0$, the components of
$s_q$ may be used as local coordinates $z_1,\ldots,z_r$ after fixing a frame of
the Hodge quotient bundle $Q_{\mathbf C}/F^1Q$. Complete them to
coordinates on $S$. For each $m\ge2$ the embedded smooth slice
$z_1=z_{r+1}^{\,m}$, $z_j=0$ for $j>r+1$, has local intersection
algebra $\mathbf C\{z_{r+1}\}/(z_{r+1}^{\,m})$. The restricted
section has differential of rank $r-1$ at the origin. Its zero has
length $m$, so Proposition~\ref{prop:period-contact} gives $m$ simple
projective parameters on the slice for each nearby rational class
outside the discriminant.

For example, let $X$ be a nonprojective two-dimensional complex torus
and fix a K\"ahler class $q$ on $X$. Here $Q_{\mathbf Q}=H^2(X,\mathbf Q)$
and $r=h^{0,2}(X)=1$. The marked deformation space is locally open in
$\operatorname{Gr}(2,4)$ \cite[\S1.1]{Catanese}. In the coordinates
above, $s_q=z_1$. On the embedded disk
$u\mapsto(u^m,u,0,0)$ the section becomes $u^m$, so its derivative
at the origin vanishes for every $m\geq2$. Each sufficiently close
rational class $q'$ outside the discriminant gives $m$ distinct
points on this disk where $q'$ is K\"ahler and the fiber is an
abelian surface.

\section{Rational curves and curvature}\label{sec:applications}

\subsection{Nefness of the canonical divisor}

A smooth projective variety with nonpseudoeffective canonical divisor
admits a minimal model program ending in a Mori fiber space
\cite[Corollary~1.3.2]{BCHM}. For compact K\"ahler manifolds, Ou
characterized nonpseudoeffectivity of $K_X$ by uniruledness
\cite[Theorem~1.1]{OuUniruled}. On a terminal space the cone theorem
detects failure of nefness by a single rational curve.

\begin{proof}[Proof of Corollary~\ref{cor:rational-curves}]
Suppose that $K_X$ is not nef. Since $(X,0)$ is klt, the cone theorem
gives a rational curve $R\subset X$ with $0<-K_X\cdot R\le 2\dim X$
\cite[Corollary~3.6]{HLX}. Let $\nu:\,\mathbf P^1\to X$ be the
normalization of $R$ followed by the inclusion. For every positive
Cartier multiple $mK_X$,
\begin{equation}\label{eq:negative-curve-restriction}
 \deg\nu^*\mathcal O_X(mK_X)=mK_X\cdot R<0,\qquad
 H^0(\mathbf P^1,\nu^*\mathcal O_X(mK_X))=0 .
\end{equation}
Hence every nonempty Cartier system $|mK_X|$ has $R$ in its base
locus. Either of the first two hypotheses of the corollary excludes
such a curve.

If $X$ is smooth, the spherical class $\nu_*[\mathbf P^1]$ pairs
with $c_1(T_X)$ to give $-K_X\cdot R>0$. The hypothesis on
$\pi_2(X)$ therefore also excludes $R$. In each case $K_X$ is nef,
and Corollary~\ref{cor:pet} gives the approximation under abundance.
\end{proof}

In particular, under abundance, failure of locally trivial algebraic
approximation forces a single $K_X$-negative rational curve to lie in
every nonempty Cartier pluricanonical base locus.

Voisin's examples in dimension $2g$, $g\ge2$, exhibit the base-locus
obstruction in Corollary~\ref{cor:rational-curves}. These blowups $X$ of
products of complex tori have integral cohomology rings that preclude
a projective fiber in any smooth deformation \cite[\S2, Theorem~3]{VoisinExamples}.
For a line $\ell$ in an exceptional fiber of the blowup along a center
of codimension $g$, the canonical divisor formula gives
$K_X\cdot\ell=-(g-1)$. A volume form on the product pulls back to a
nonzero section of $K_X$, so every $|mK_X|$, $m>0$, is nonempty and
has $\ell$ in its base locus by \eqref{eq:negative-curve-restriction}.

\subsection{Curvature criteria}

\begin{proof}[Proof of Corollary~\ref{cor:curvature}\,\ref{item:curvature-ricci}]
The forms $\varepsilon\omega_0-\operatorname{Ric}(\omega_\varepsilon)$
in \eqref{eq:ricci-bound} are semipositive and represent
$2\pi c_1(K_X)+\varepsilon[\omega_0]$. Hence $K_X$ is nef.
Conversely, nefness gives a form $\theta_\varepsilon\in2\pi c_1(K_X)$
with $\theta_\varepsilon\ge-\varepsilon\omega_0$, and Yau's theorem
realizes $-\theta_\varepsilon$ as the Ricci form of a metric in $[\omega_0]$
\cite{Yau}. In particular, a K\"ahler metric of nonpositive Ricci curvature
satisfies the hypothesis.

By abundance, $K_X$ is semiample, so Theorem~\ref{thm:main} gives a
smooth approximation with fixed Iitaka base $Y$. Fix $m>0$ such that
$\omega_X^{\otimes m}\simeq f^*A$ for a very ample line bundle $A$ on
$Y$. Let $\iota$ be the embedding defined by $A$ and normalize
the Fubini--Study form by $[\omega_{\rm FS}]=2\pi c_1(\mathcal O(1))$.
By \eqref{eq:fixed-base-descent}, $\mathcal A_t\otimes A^{-1}$ belongs
to $\operatorname{Pic}^0(Y)$, so $c_1(\mathcal A_t)=c_1(A)$ on the fixed
base. Since $\omega_{X_t}^{\otimes m}\simeq f_t^*\mathcal A_t$, we have
\[
             -\tfrac1m[(\iota\circ f_t)^*\omega_{\rm FS}]=2\pi c_1(T_{X_t})\qquad(t\in\Delta).
\]
The pullback of the Fubini--Study form is semipositive on $X_t$.
Yau's theorem therefore gives, in each K\"ahler class on $X_t$, a metric
whose Ricci form is the nonpositive form $-(\iota\circ f_t)^*\omega_{\rm FS}/m$.
\end{proof}

Cao records Peternell's question whether nefness of $K_X$ or of $-K_X$
implies algebraic approximation \cite[p.~394]{CaoApprox}. When $-K_X$
is Hermitian semipositive, Cao
obtained approximation by equivariant deformation on a finite cover
\cite[Theorem~3.6]{CaoApprox}. Here parallel two-forms give a family
on $X$ to which Theorem~\ref{thm:relative-density} applies with base
$B$ a point. In this case the rank condition is Green's infinitesimal
criterion \cite[Proposition~5.20]{VoisinII}.

\begin{proof}[Proof of Corollary~\ref{cor:curvature}\,\ref{item:curvature-anticanonical}]
Choose a K\"ahler metric $\omega$ whose Ricci form is the semipositive
curvature form representing $2\pi c_1(-K_X)$, by Yau's theorem
\cite{Yau}. When $c_1(X)=0$ in real cohomology, choose $\omega$ to be
Ricci-flat. The Bochner formula makes every holomorphic two-form
parallel. By the K\"ahler identities and conjugation, every harmonic
$(0,2)$-form is therefore parallel.

If $h^{0,2}(X)=0$, all real degree-two classes have type $(1,1)$.
The open K\"ahler cone contains a rational class, so Kodaira's
criterion gives projectivity and the constant family suffices.

Choose a basis $\{\beta_j\}$ of the harmonic $(0,2)$-forms when
$h^{0,2}(X)>0$. Raising an index with $\omega$ defines a tensor
$\mu_j\in A^{0,1}(X,T^{1,0}X)$ by
$\omega(\mu_j(\bar u),\bar v)=\tfrac12\beta_j(\bar u,\bar v)$ for
$\bar u,\bar v\in T^{0,1}X$. Thus
\[
 (i_{\mu_j}\omega)(\bar u,\bar v)
 =\omega(\mu_j(\bar u),\bar v)-\omega(\mu_j(\bar v),\bar u)
 =\beta_j(\bar u,\bar v).
\]
Since $\omega$ and the $\beta_j$ are parallel, so are the $\mu_j$.
In holomorphic normal coordinates centered at any point of $X$, all
first derivatives of the $\mu_j$ vanish at the center. Consequently
$\bar\partial\mu_j=0$ and $[\mu_j,\mu_k]=0$ on $X$. The Beltrami
differential $\mu(t)=\sum_j t_j\mu_j$ satisfies the Maurer--Cartan
equation. Its graph distribution together with
$\partial/\partial\bar t_j$ is integrable since $\mu(t)$ depends
holomorphically on $t$. We thus obtain a smooth deformation over a
small polydisk of dimension $h^{0,2}(X)$.

For $B$ a point, the real edge map surjects onto $H^{0,2}(X)$ by Hodge
decomposition. By \eqref{eq:relative-linear-term}, the differential
$d_0(-R_{[\omega]})$ sends $\partial/\partial t_j$ to $[\beta_j]$.
These images form a basis of $H^{0,2}(X)$, so the differential is
surjective. Here \eqref{eq:rel-morse} reduces to $\int_X\omega^{\dim X}>0$.
Theorem~\ref{thm:relative-density} gives
dense Moishezon fibers near the origin. They are projective because
the nearby fibers are K\"ahler by stability \cite{KodairaSpencerStability}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:curvature}\,\ref{item:curvature-bisectional}]
By Liu's structure theorem, there is a finite \'etale cover
$p:\,X'\to X$ for which $X'$ is a holomorphic metric torus bundle
$a:\,X'\to N$ with flat fibers and ample $K_N$
\cite[Theorem~2]{LiuB}. The linear
parts of the transition maps preserve the lattice and the Hermitian
metric of the model torus. They form a finite group, since the lattice
automorphism group is closed and discrete and the unitary group is
compact. Translations fix the holomorphic volume form of the torus,
so the transition maps act on its span through a character of finite
order $e$. Thus $K_{X'/N}^{\otimes e}$ is trivial, and
$K_{X'}^{\otimes e}\simeq a^*K_N^{\otimes e}$.

Choose $m>0$ such that $K_{X'}^{\otimes m}$ is globally generated.
For any $x\in X$, sections vanishing at one of the finitely many
points of $p^{-1}(x)$ form a finite union of proper hyperplanes.
Choose a section outside that union. Its norm is a section of
$K_X^{\otimes m\deg p}$ nonzero at $x$, since $p$ is \'etale.
Hence $K_X$ is semiample. Theorem~\ref{thm:main} now gives the smooth
approximation with fixed Iitaka base.
\end{proof}

\section*{Author statement}
Our work on algebraic approximation began with the period equations
we developed in \emph{Sections of Hodge bundles II} \cite{HodgeII}.
More recently, we used the weight-two period map to characterize the
projective locus in the reduced Kuranishi space of a compact
K\"ahler manifold with semiample canonical bundle.

We used ChatGPT to help complete the birational arguments for compact
K\"ahler spaces in our proof of algebraic approximation over a fixed
Iitaka base. Both authors have reviewed the entire manuscript, including
all statements and proofs, and take full responsibility for its contents.

We had planned to include further applications of the decomposition
theorem and of our description of the projective locus. After
Christopher Hacon and Pengchao Wang posted their paper on algebraic
approximation \cite{HWApprox}, we decided to release the present
manuscript while work on those applications continues.

\end{document}